\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,longtable,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
  bookmarksnumbered=true,pdflang={en},
  pdftitle={Inversion and periodic points of excellent Frobenius lifts on Laurent pencils},
  pdfauthor={Santiago Pineda Montoya},pdfkeywords={Excellent Frobenius lift, rational continuation, Dwork crystals, periodic points, Laurent pencils}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{example}[lemma]{Example}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Fp}{\mathbb F_p}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\CT}{\operatorname{CT}}

\newcommand{\hw}{\mathrm{hw}}

\theoremstyle{definition}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\begin{document}

\title[Inversion and periodic points of excellent Frobenius]{Inversion and periodic points of excellent Frobenius lifts on Laurent pencils}
\author{Santiago Pineda Montoya}
\address{Independent Researcher, Medell\'in, Colombia}
\date{December 27, 2026}
\begin{abstract}
For the hypercubic pencil in dimension $n\ge2$ and every odd prime,
we prove that the excellent Frobenius lift satisfies
$s(t)s(4^{-n}/t)=4^{-n}$. Thus $s$ fixes both $\pm2^{-n}$
whenever integral rational continuation exists. We classify the
admitted finite residue discs over every finite extension of
$\mathbb Q_p$ and count periodic orbits with prescribed symmetries.
Two vertex coefficients determine the periodic lift to arbitrary
precision on the ordinary open of four families. A triangular
elimination extends the calculation to odd primes dividing the
order of the symmetry group.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
{\small\tableofcontents}

\section{Introduction}\label{sec:intro}

Let $p$ be an odd prime and let $n\ge1$. Consider the Laurent polynomial
and the pencil
\[
 g(\mathbf x)=\prod_{i=1}^n(x_i+x_i^{-1}),\qquad
 f_t(\mathbf x)=1-tg(\mathbf x),\qquad a=2^{-n}.
\]
The canonical coordinate $q(t)=t+O(t^2)$ at the cusp $t=0$ has inverse
$t(q)$. The excellent Frobenius lift of Beukers and Vlasenko
\cite[Definition~7.14]{BV} sends $t$ to
\[
 s(t)=t\big(q(t)^p\big),\qquad q(s(t))=q(t)^p .
\]
Here each vertex coefficient of $g$ equals one, so the normalizing
factor in that definition is one. By \cite[Corollary~7.11]{BV},
$q(t)\in t\Zp[[t]]$. Its inverse is integral since the linear
coefficient is one. Reduction of $q(t)^p$ gives $q(t^p)$ modulo $p$,
hence $s(t)\equiv t^p\pmod p$.

At the end of \cite[\S8]{BV}, Beukers and Vlasenko conjecture that
$s(a)=a$ for $n\ge3$. There are two questions here. How is $s(a)$
defined when $a$ is a unit and the defining series is based at zero?
When the value exists, what forces it to equal $a$? We address the
second question through a symmetry of the parameter
\[
 I(t)=\frac{a^2}{t},\qquad I^2(t)=t,\qquad I(\pm a)=\pm a.
\]
For the first question we classify the unit discs on which the generic
lift extends by compatible rational approximations with integral values.

\subsection{The generic ring and the rings of residue discs}
Write $\bar b$ for the residue of $b\in\Zp^\times$ and set
\[
 R=\varprojlim_j\Zp[t]_{(p)}/p^j,\qquad
 R_b=\varprojlim_j\Zp[t]_{(p,t-b)}/p^j .
\]
All completions in this paper are with respect to $(p)$ unless otherwise
specified. The ring $R$ is a complete discrete valuation ring with
uniformizer $p$ and residue field $\Fp(t)$. The ring $R_b$ depends only
on $\bar b$. Its reduction is the local ring
$\Fp[t]_{(t-\bar b)}$. We normalize the valuation by $v_p(p)=1$ and set
$v_p(0)=+\infty$.

Inclusion of the localizations induces an injection $R_b\hookrightarrow R$
satisfying
\begin{equation*}
 R_b\cap p^jR=p^jR_b\qquad(j\ge1).
\end{equation*}
Indeed, reduction modulo $p$ is the inclusion of a local domain in its
fraction field. If an element maps into $pR$, it reduces to zero in the
source and can be divided by $p$ there. Since $R$ is $p$-torsion free,
iteration proves the assertion at each precision. Separation proves
injectivity. We use the same argument for other maps of $p$-adically
complete rings below.

For $c\in b+p\Zp$, every denominator allowed in $\Zp[t]_{(p,t-b)}$
takes a unit value at $c$. Evaluation at $c$ thus induces maps modulo
every $p^j$, and their inverse limit is a homomorphism
$R_b\to\Zp$. If $v\in R_b$ has $\bar v(\bar b)\ne0$, its reduction is
invertible in the local ring. Lifting this inverse gives $w$ with
$vw=1-pd$ for some $d\in R_b$. The geometric series
$w\sum_{k\ge0}(pd)^k$ is then the inverse of $v$ in $R_b$.

\begin{definition}\label{def:continuation}
An element of $R$ admits \emph{integral rational continuation} to the
disc $b+p\Zp$ if it lies in $R_b$. Equivalently, at each precision $p^j$
it admits a representative that is a quotient of polynomials over
$\Zp$ whose denominator is a unit at $b$.
\end{definition}
The representatives in this definition are automatically compatible in
the local quotients by the preceding intersection formula. A failure of
continuation below always refers to this specific notion.

Let $\hw^{(1)},\hw^{(2)}$ denote the two normalized Hasse--Witt
determinants of the symmetric crystal. We give coefficient formulas
in Section~\ref{sec:cartier}. Their reductions $H_1,H_2$ satisfy
$H_i(0)\ne0$. Beukers and Vlasenko \cite[Theorem~7.15]{BV} construct
$s$ in
\[
 R_{\rm ord}=\widehat{\Zp[t,1/\hw^{(1)},1/\hw^{(2)}]}.
\]
This ring embeds both in $R$ and in $\Zp[[t]]$. To compare these
embeddings, put $\mathcal K=\widehat{\Zp[[t]][1/t]}$. The maps
\[
 R_{\rm ord}\longrightarrow R\longrightarrow\mathcal K,\qquad
 R_{\rm ord}\longrightarrow\Zp[[t]]\longrightarrow\mathcal K
\]
agree on polynomials and on the two inverses, hence everywhere by
continuity. The second map in the first chain exists because every
denominator inverted in $R$ has nonzero reduction in $\Fp((t))$.
All maps displayed are injective by reduction and separation. In
particular, an identity of elements of $R$ may be checked using their
cusp expansions in $\mathcal K$.

\subsection{Main results}
\begin{introtheorem}[Inversion]\label{th:inv}
For $n\ge2$, the excellent Frobenius lift satisfies
\[
 \boxed{\ s(t)s(I(t))=a^2\ }\qquad\text{in }R .
\]
It admits integral rational continuation on the disc of $b$ if and only
if it does so on the disc of $I(b)$. If $b=\pm a$ and $s\in R_b$,
then $s(b)=b$.
\end{introtheorem}

\begin{introtheorem}[Domain of specialization]\label{th:dom}
For $b\in\Zp^\times$ the following table gives necessary and sufficient
conditions for $s\in R_b$.
\[
\begin{array}{c|l}
 \text{Dimension}&\text{Condition at }\bar b\\ \hline
 1&\text{none}\\
 2,3&H_1(\bar b)\ne0\\
 n\ge4&H_1(\bar b)H_2(\bar b)\ne0
\end{array}
\]
\end{introtheorem}

\begin{corollary}\label{cor:disc}
The two discs of $\pm a$ admit integral rational continuation for every
odd prime in dimensions one and two. In dimension three the exact
condition is $p\equiv1\pmod4$. In dimension at least four the exact
condition is $H_1(\bar a)H_2(\bar a)\ne0$. Whenever the continuation
exists, $s(a)=a$ and $s(-a)=-a$.
\end{corollary}

In particular Theorem~\ref{th:inv} proves the fixed-point assertion
where the specialization in \cite{BV} is defined. Theorem~\ref{th:dom}
also describes what happens on discs where the original sufficient
criterion fails. For instance, in dimension three the first Hasse--Witt
polynomial at $a=1/8$ is the reduction of
$\sum_{j=0}^{(p-1)/2}\binom{2j}{j}^3/64^j$. At $p=3$ this gives
$1+8/64=9/8\equiv0$. At $p=5$ the additional term $216/4096$
gives $1+2+1\equiv4$. Consequently $s(1/8)$ is defined in our sense at $p=5$, while the
disc at $p=3$ fails the continuation criterion.

The restriction $n\ge2$ in Theorem~\ref{th:inv} is essential.
For $n=1$ and $p=3$, the formula of Section~\ref{sec:small}
gives $s(t)=t^3/(1-3t^2)$. In this case
\[
 s(t)s\big(1/(4t)\big)=
 \frac{4^{-3}}{(1-3t^2)(1-3/(16t^2))}
\]
is nonconstant, even though $s$ fixes both $1/2$ and $-1/2$.

\subsection{Geometric residues and periodic parameters}

\begin{introtheorem}[Geometric discs and periodic parameters]\label{th:periods}
Let $K/\mathbb Q_p$ be finite with residue field $k$. For any
$\xi\in k^\times$, the table of Theorem~\ref{th:dom} over $k$
is necessary and sufficient for integral rational continuation to
the residue disc of $\xi$. In each admitted disc there is exactly
one periodic point of $s$. It lies in the maximal unramified subfield
of $K$ and its exact period equals $[\Fp(\xi):\Fp]$. The disc of zero
contributes the fixed point zero. For $n\ge2$ the correspondence
between residue classes and periodic points respects inversion and
negation.
\end{introtheorem}

Section~\ref{sec:geometric} gives an explicit procedure for computing
the points and a count in each degree. In the terminology of
Vlasenko \cite[Exercise~45 and Problem~46]{Vlasenko}, the hypercubic
classification is supplemented by the algorithm of
Section~\ref{sec:general46} on the common ordinary opens of all
four families. Proposition~\ref{prop:digits46} computes one digit
at a time, and Corollary~\ref{cor:converse46} recovers the full
family of congruences from two vertex moments.

Section~\ref{sec:wildordinary} extends this computation to all odd
primes on the ordinary locus. We distinguish the calculation of
fixed points there from the determination of every disc to which
the lift extends. The latter question is settled in dimension two
by the domain tests in Section~2\,\cite{P08} and
Corollary~4.4\,\cite{P08}. In this article we give the
general criterion for obtaining the next digit even at a zero of
a determinant. No assertion on the maximal domains of the other
three families is needed to prove Theorems~\ref{th:inv}--\ref{th:periods}.
For the simplex a stronger polynomial nonvanishing question
is posed in Conjecture~6.2\,\cite{P08}. For the hyperoctahedron
and type $A_n$ the necessity of both factors in all dimensions
$n\ge4$ is Conjecture~9.4\,\cite{P08}.

\subsection{Relation to earlier work and outline of the proof}
Dwork's treatment of excellent lifts for elliptic curves
\cite[\S\S7--8]{Dwork} supplies the modular input in low dimension.
Nemoto \cite{Nemoto} studies inversion for Dwork's $p$-adic
hypergeometric function. Here the unknown is the image of the
parameter under a lift determined by the canonical coordinate.
The question of period truncations in \cite[Conjecture~7.5]{BV} is
treated separately for factorial ratios in \cite{PM}.

A single family of congruences involves both a scalar and a change
of variable. We use the two index families $p^r$ and $3p^r$. At
$r=0$ they detect the two coefficients of an affine polynomial.
Section~\ref{sec:cartier} derives their congruences by expanding at
a vertex. Section~\ref{sec:operador} constructs an operator on
restricted power series that removes one base-$p$ digit while
preserving a reflection symmetry. Section~\ref{sec:reflex} uses
both families to recover the change of variable from the reflected
congruences. The determinant of the two tests has valuation exactly
$r$ at height $r$, so precision $2r+2$ suffices even after division.

Sections~\ref{sec:necessary} and~\ref{sec:cubica} extract obstructions
to local regularity from the quadratic and cubic terms of this
operator. Section~\ref{sec:small} treats the remaining dimensions by
an elementary identity and the Legendre parameter. Section~\ref{sec:examples} illustrates the criteria.

Section~\ref{sec:geometric} passes to geometric residues.
In Section~\ref{sec:general46} the two columns of the vertex
expansion determine the periodic lift by successive congruences.
Section~\ref{sec:obstruct46} gives the local test before evaluation,
and Section~\ref{sec:wildordinary} proves the requisite identities
without dividing by the order of a symmetry group.

Section~\ref{sec:twisted15} refines the periodic point count by
the stabilizer of each cycle under inversion and negation. Its
finite-field input is the action on Frobenius orbits studied in
the context of invariant irreducible polynomials~\cite{Reis15}.
The domain test here removes the inadmissible residues before
lifting the surviving cycles. In particular the symmetry statement
requires information beyond the formal truncation congruence
of~\cite{PM}.

For the scope of the comparison, the author also described local
linearization on ordinary discs in the withdrawn
manuscript~\cite{WPM16}. We mention that record for provenance only.
All local arguments used here are given below or referred to their
respective sources. The converse problem asks which excluded discs
can nevertheless admit integral continuation.

\subsection*{Proof strategy and dependencies}

Contraction constructs a periodic point after a separate
calculation has established integral continuation to its residue disc.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[n/.style={draw=black!60,align=center,font=\small,inner sep=3pt,text width=4.06cm,minimum height=1.25cm},e/.style={n,draw=citeblue,dashed},m/.style={n,fill=black!7},arr/.style={-{Stealth[length=1.7mm]},thin}]
\node[e] (v0) at (0.0,0.0) {Dwork crystals \cite{BV}};
\node[n] (v1) at (4.97,0.0) {Two moments and reflection, \S\ref{sec:operador}};
\draw[arr] (v0) -- (v1);
\node[m] (v2) at (9.94,0.0) {Inversion, Theorem~\ref{th:inv}};
\draw[arr] (v1) -- (v2);
\node[e] (v3) at (0.0,-1.77) {Ordinary locus \cite{BV}};
\node[n] (v4) at (4.97,-1.77) {Local obstructions and low dimensions};
\draw[arr] (v3) -- (v4);
\node[m] (v5) at (9.94,-1.77) {Domain and cycles, Theorems~\ref{th:dom} and~\ref{th:periods}};
\draw[arr] (v4) -- (v5);
\end{tikzpicture}
\caption{The first argument recovers the parameter from a pair of moments. The second determines where the resulting map can be evaluated.}
\end{figure}

\section{Two families of Cartier congruences}\label{sec:cartier}

\subsection{The lattice and the period}
For $\mathbf v\in\mathbb Z^n$ use $[\mathbf x^{\mathbf v}]$ for
coefficient extraction, and $\CT$ for extraction at $\mathbf v=0$.
Write $\mathbf1=(1,\ldots,1)$. In applying \cite[\S7]{BV} we take
the lattice spanned by the support of $g$,
\[
 \Gamma=\{\mathbf v\in\mathbb Z^n\mid
 v_i\equiv v_j\pmod2\text{ for all }i,j\}.
\]
The vertices of the cube $[-1,1]^n$ all lie in $\Gamma$. They
generate $\mathbf1$ and the vectors $2e_i$, the latter by subtraction
of adjacent vertices. These vectors generate all of $\Gamma$, since
one can subtract $\mathbf1$ from a vector with odd entries. The index
is $2^{n-1}$, obtained by counting the two allowed parity vectors.

The only lattice points of the cube in $\Gamma$ are zero and the
vertices. The coordinate forms defining its faces have integral
values on $\Gamma$ and take the value one at a vertex, hence are
primitive in the dual lattice. Thus the cube is reflexive in this
lattice. The inversions $x_i\mapsto x_i^{-1}$ independently change
the signs of the coordinates. They generate a transitive group on the
vertices of order $2^n$. Both the order and the lattice index are
prime to $p$, even if $p\mid n!$. These facts verify the hypotheses
of \cite[Theorem~7.3]{BV}. Moreover
$p\mathbb Z^n\cap\Gamma=p\Gamma$, since division by the odd number
$p$ preserves equality of parities. Thus Cartier extraction on the
support lattice coincides with ambient Cartier extraction.

In the expansion in powers of $t$, each coordinate in a monomial of
$g^j$ has the parity of $j$. For $j=2k$ the constant coefficient of
each $(x_i+x_i^{-1})^{2k}$ is $\binom{2k}{k}$. Therefore
\[
 F(t)=\CT\frac{1}{f_t}=\sum_{k\ge0}\binom{2k}{k}^{n}t^{2k}.
\]
Let $F(t)\log t+G(t)$ be the logarithmic solution with $G(0)=0$
of the rank-two equation in \cite[Proposition~7.6 and
Remark~7.12]{BV}. The coefficient construction of \cite[\S9]{BV}
can be made explicit in this family. For an integer $Q\ge0$, extraction
of $\mathbf x^{Q\mathbf1}$ in $g^j$ requires $j=Q+2k$ and
exactly $k$ choices of $x_i^{-1}$ in each factor. Thus
\[
 [\mathbf x^{Q\mathbf1}]\frac1{f_t}
 =t^Q\sum_{k\ge0}\binom{2k+Q}{k}^nt^{2k}.
\]
After removing $t^Q$ each coefficient is polynomial in $Q$. The
logarithmic derivative of
$\binom{2k+Q}{k}=\prod_{i=1}^k(k+i+Q)/i$ at $Q=0$ is
$\sum_{i=k+1}^{2k}1/i$. Differentiation at zero of the prefactor
$t^Q$ contributes $F\log t$, and \cite[Proposition~9.1]{BV} identifies
the remaining term with $G$. We obtain
\[
 G(t)=n\sum_{k\ge1}\binom{2k}{k}^n
        \left(\sum_{i=k+1}^{2k}\frac1i\right)t^{2k},
 \qquad q(t)=t\exp\!\left(\frac{G(t)}{F(t)}\right).
\]
Both $F$ and $G$ are even. Thus $q$, its inverse, and $s$ are odd,
the last assertion using $p$ odd.

\subsection{Normalization of the two determinants}
We may use the auxiliary lift $t\mapsto t^p$ to compute the
reductions of the determinants by \cite[Lemma~7.2]{BV}. Define
\[
 \mathcal B=2 f_t^{p-2}\big(1-t^p g(\mathbf x^p)\big)-f_t^{2p-2}.
\]
For $i=0,1$ put
\[
 \mathsf M_{i0}=\CT\big((tg)^i\mathcal B\big),\qquad
 \mathsf M_{i1}=t^{-p}[\mathbf x^{p\mathbf1}]
                  \big((tg)^i\mathcal B\big).
\]
The factor $t^{-p}$ causes no pole. In each term of this expansion
the degree in $t$ bounds the absolute value of each exponent in
$\mathbf x$. The level-two basis is $1/f_t^2,tg/f_t^2$.
Cartier extraction selects the coefficients at zero and at $p\mathbf1$
before division of the exponents by $p$. By symmetry the latter
coefficient determines the coefficient at every vertex. Dividing
by $t^p$ expresses it relative to the lifted second basis vector.
With this convention the two reductions are
\[
 H_1=\overline{\CT f_t^{p-1}},\qquad
 H_2=\overline{\det\mathsf M/p}.
\]
The bar means reduction modulo $p$ after the indicated division.
The divisibility $p\mid\det\mathsf M$ follows from
\cite[Proposition~5.7]{BV}.

For the first determinant, use
$(-1)^k\binom{p-1}{k}\equiv1\pmod p$ and the expression for $F$ to
get
\[
 H_1(t)=\sum_{j=0}^{(p-1)/2}\overline{\binom{2j}{j}^{n}}\,t^{2j}.
\]
For the second determinant, $\mathsf M_{00}(0)=1$ and
$\mathsf M_{10}(0)=0$. To compute $\mathsf M_{11}(0)$ we need total
$t$-degree $p$ in $tg\mathcal B$. The factor $2tg f_t^{p-2}$ has
degree at most $p-1$, while the part with $t^pg(\mathbf x^p)$ has
degree at least $p+1$. The coefficient from $-tg f_t^{2p-2}$ is
\[
 -\binom{2p-2}{p-1}[\mathbf x^{p\mathbf1}]g^p
 =-\binom{2p-2}{p-1}.
\]
This binomial coefficient contains exactly one factor of $p$, since
$(2p-2)!$ contains one and $(p-1)!$ contains none. Both $H_1(0)$
and $H_2(0)$ are therefore nonzero. Section~\ref{sec:det} will give
formulas over $\Fp$ for both determinants.

\subsection{Reversing the vertex polynomial}
Throughout the proof we put
\[
 h=(p-1)/2,\qquad\varepsilon=(-1)^{nh},\qquad z=(a/t)^2 .
\]
For an odd positive integer $M$ set $K=(M-1)/2$. Write
\[
 w_j=\frac{(1/2)_j}{j!}=\frac1{4^j}\binom{2j}{j},
 \qquad W_M(j)=(-4)^j\binom{K+j}{2j}
 \quad(0\le j\le K).
\]
The notation $(y)_j$ denotes the rising factorial, with $(y)_0=1$.
We extend $W_M$ to $K+1$ by zero. For $1\le j\le K+1$ one has
\begin{align*}
 \frac{W_M(j)}{W_M(j-1)}
 &=-4\,\frac{(K+j)(K-j+1)}{2j(2j-1)}\\
 &=\frac{j-1/2}{j}\left(1-\frac{M^2}{(2j-1)^2}\right).
\end{align*}
The initial value is one. It follows that
\[
 W_M(j)=w_j\prod_{i=1}^j\left(1-\frac{M^2}{(2i-1)^2}\right).
\]
We will separate factors in this product, but use the binomial
formula to retain integrality even when an individual denominator
is divisible by $p$.

Let $\mathcal A=R\langle x\rangle$ be the ring of restricted power
series in a single auxiliary variable $x$. Thus
$\sum_{i\ge0}c_ix^i\in\mathcal A$ means $c_i\in R$ and
$v_p(c_i)\to\infty$. Evaluation at any element of $R$ converges,
and congruences in $\mathcal A$ hold coefficient by coefficient.
For $u\in R^\times$ and $H\in\mathcal A$ write
\[
 E_M(u,H)=\sum_{j=0}^{K} W_M(j)^n u^jH(j).
\]
In the polynomial of \cite[Proposition~7.17]{BV}, put $j=K-k$.
Since $M-1-k=K+j$ and $(-4)^{nj}z^j=(-1)^{nj}t^{-2j}$, this gives
\begin{align*}
 P_M(t)
 &=t^{-M}\sum_{k=0}^K(-1)^{nk}
                  \binom{M-1-k}{k}^{n}t^{2k}\\
 &=t^{-1}(-1)^{nK}\sum_{j=0}^K
                  \binom{K+j}{2j}^{n}(-1)^{nj}t^{-2j}
 =t^{-1}(-1)^{nK}E_M(z,1).
\end{align*}

\subsection{Cartier extraction on two index families}
For a Laurent expansion $\eta=\sum_{\mathbf v}c_{\mathbf v}\mathbf
x^{\mathbf v}$ the Cartier operator is given by
$\mathscr C_p\eta=\sum_{\mathbf v}c_{p\mathbf v}\mathbf x^{\mathbf v}$.
The filtration term $\mathscr F_2$ of \cite[Definition~3.1]{BV}
satisfies $\mathscr C_p^r\eta\in p^{2r}\widehat\Omega^{\sigma^r}$
for $\eta\in\mathscr F_2$, where $\widehat\Omega^{\sigma^r}$ denotes
the completed module with the parameters lifted $r$ times. In
particular, in an integral vertex expansion,
\[
 [\mathbf x^{p^r\mathbf v}]\eta
   =[\mathbf x^{\mathbf v}]\mathscr C_p^r\eta\in p^{2r}R
 \qquad(r\ge0).
\]
This is the implication from Cartier divisibility to coefficient
divisibility in \cite[Lemma~3.3]{BV}.

\begin{lemma}[Two families of congruences]\label{lem:cong}
Write $U(t)=F(t)/F(s(t))$ for the scalar defined by its cusp
expansion. Then $U\in R^\times$, and, for $M=mp^r$ with $m=1,3$
and $r\ge0$,
\[\tag{1}\label{eq:cong}
 P_{pM}(t)\equiv U(t)P_M(s(t))\pmod {p^{2r+2}} .
\]
\end{lemma}

\begin{proof}
Under the lattice hypotheses verified above, \cite[Theorem~7.3,
equation~(18)]{BV} gives in the ordinary completed base
\[
 \mathscr C_p(1/f_t)-U(t)/f_{s(t)}\in p^2\mathscr F_2^\sigma.
\]
The scalar belongs to $R_{\rm ord}$ by the level-one decomposition
in \cite[\S7, equation~(17)]{BV}. Its expression at the cusp follows
by taking constant terms there. The constant coefficient of a member
of $\mathscr F_2^\sigma$ lies in $p^{2r}$ for every $r$, since it
is preserved by every Cartier extraction. It vanishes by separation.
We get $F(t)=U(t)F(s(t))$, which identifies $U$ because $F(s(0))=1$.

We now pass to $R$. Here $t$ and $s(t)$ are units since they reduce
to $t$ and $t^p$ in $\Fp(t)$. To extend the lift to $R$ by continuity, observe that
if a polynomial $D$ has nonzero reduction then so does $D(s)$, whose
reduction is $\bar D(t)^p$. In particular all lifted vertex
coefficients are units in $R$. The preceding Cartier inclusion
remains valid after changing the base, as do the divisibilities of
its iterates.

For the expansion at the vertex $-\mathbf1$ factor
$g=(x_1\cdots x_n)^{-1}\prod_i(1+x_i^2)$. Expanding in $(tg)^{-1}$
gives
\[
 \frac{1}{1-tg}
 =-\sum_{j\ge1}t^{-j}\prod_{i=1}^n
          \frac{x_i^j}{(1+x_i^2)^j}.
\]
In a given summand the coefficient at $\mathbf x^{M\mathbf1}$
can be nonzero only if $M-j=2k\ge0$. In each coordinate
$[X^k](1+X)^{-j}=(-1)^k\binom{j+k-1}{k}$. Hence the coefficient
at $\mathbf x^{M\mathbf1}$ is
\[
 -\sum_{k=0}^{K}t^{-(M-2k)}(-1)^{nk}
      \binom{M-1-k}{k}^{n}=-P_M(t).
\]
The same minus sign occurs for $s(t)$ in place of $t$.

Cartier extraction at $M\mathbf1$ on the left therefore gives
$-P_{pM}(t)+U(t)P_M(s(t))$. On the right one has the initial
factor $p^2$ and a further $p^{2r}$ since $M\mathbf1=p^r m\mathbf1$.
This proves \eqref{eq:cong}. It uses divisibility by $p^r$ alone,
so it includes $p=m=3$. The case $m=1$ recovers
\cite[Proposition~7.17]{BV}.

Finally $P_1(s)=s^{-1}$, and the term $t^{-p}$ of $P_p(t)$ has
coefficient one. Thus $P_p(t)$ is nonzero modulo $p$ in the generic
ring, and \eqref{eq:cong} at $M=1$ gives $\bar U=\bar s\,\overline{P_p(t)}
\ne0$.
\end{proof}

\begin{example}\label{ex:zero}
At the initial level,
$W_1(0)=W_3(0)=1$ and $W_3(1)=-4$. Hence
\[
 E_1(u,H)=H(0),\qquad E_3(u,H)=H(0)+(-4)^n uH(1).
\]
Their difference detects $H(1)$ since $(-4)^nu$ is a unit. This
explains the choice of $m=3$ alongside $m=1$.
\end{example}

\section{Digit operators and reflection}\label{sec:operador}

Assume $n\ge2$ until the one-dimensional calculation in
Section~\ref{sec:small}. Let $\iota$ be the automorphism of $R$
induced by $t\mapsto I(t)$. Indeed $t$ is a unit in $R$, and if
$\bar D(t)\ne0$ then $\bar D(\bar a^2/t)\ne0$. Consequently the
substitution on polynomials extends first to the localization and
then by continuity to $R$. We have $\iota^2=1$ and $\iota z=1/z$.
On $\mathcal A$ it acts on the coefficients, leaving $x$ fixed.

\subsection{The gamma quotient}
For $k\ge1$ put
\[
 \Gamma_p(k)=(-1)^k\prod_{\substack{1\le i<k\\ p\nmid i}}i
\]
and extend by continuity to $\Zp$ as in \cite{Morita}.
For completeness, in a block of $p^r$ consecutive integers the
product of the units is $-1$ modulo $p^r$ for $r\ge1$.
Pair each unit with its inverse. The only unpaired units are
$1,-1$, since $p$ is odd. The factor $(-1)^{p^r}$ cancels this
sign, so $\Gamma_p(k+p^r)\equiv\Gamma_p(k)\pmod{p^r}$.
This proves that the extension exists and takes values in
$\Zp^\times$.

For $y\in\Zp$ denote by $a_0(y)\in\{1,\ldots,p\}$ its residue
representative. The two identities we need are
\[
 \frac{\Gamma_p(y+1)}{\Gamma_p(y)}
 =\begin{cases}-y&y\in\Zp^\times,\\-1&y\in p\Zp,\end{cases}
 \qquad
 \Gamma_p(y)\Gamma_p(1-y)=(-1)^{a_0(y)} .
\]
The first follows from the product and continuity. For the second,
put $D(y)=\Gamma_p(y)\Gamma_p(1-y)$. The first identity gives
$D(y+1)/D(y)=-1$ on the units and $1$ on $p\Zp$. These are exactly
the successive ratios of $(-1)^{a_0(y)}$, including the change
from $p$ to $1$ of the chosen representative. Both functions take
the value $-1$ at $y=0$, proving the claim by density.

The variable reflection and the quotient are
\[
 Jx=-\tfrac12-x,\qquad (JH)(x)=H(Jx),\qquad
 L(y)=\frac{\Gamma_p(1)\Gamma_p(y+1/2)}
            {\Gamma_p(1/2)\Gamma_p(y+1)}.
\]
The substitution $J$ is an involution of $\mathcal A$. A restricted
series can be evaluated at this affine polynomial because all powers
of $Jx$ have integral coefficients.

\begin{lemma}[Interpolation on a residue class]\label{lem:gamma}
For every $d\in\mathbb Z$, $L(px+d)$ is represented by an element
of $\Zp\langle x\rangle$ which is affine modulo $p^2$ with slope
in $p\Zp$. Let $V(k)=L(p(k+1))/L(pk)$. If $p\ge5$, then for some
$d_0,\gamma\in\Zp$,
\[
 \log L(px)\equiv p d_0x+p^3\gamma x^3\pmod{p^4},
 \qquad d_0\equiv\frac{\log V(0)}{p}\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
\emph{Step 1. A difference equation.}
The normalization gives $L(0)=1$. The functional equation, applied
$p$ times, removes one nonunit in each product. With
\[
 \mathcal D=\{1/2,3/2,\ldots,p-1/2\}\setminus\{p/2\}
\]
we find
\[
 V(x)=\frac{\prod_{a\in\mathcal D}(px+a)}
             {\prod_{b=1}^{p-1}(px+b)} .
\]
The two lists reduce to the same set $\Fp^\times$, so $V(0)$
is in $1+p\Zp$. Dividing each factor by its constant term gives
$V(x)\in1+p\Zp\langle x\rangle$. Write
$\log V(x)=\sum_{j\ge0}c_jx^j$. Then $c_0=\log V(0)$ and
\[
 c_j=\frac{(-1)^{j+1}p^j}{j}
 \left(\sum_{a\in\mathcal D}a^{-j}-\sum_{b=1}^{p-1}b^{-j}\right),
 \qquad v_p(c_j)\ge j+1-v_p(j)\quad(j\ge1).
\]
The additional factor of $p$ comes from equality of the two sums
in the residue field.

\smallskip
\emph{Step 2. Summation without loss of convergence.}
Let $T_j(k)=\sum_{i=0}^{k-1}i^j$ for $j\ge1$. Writing a power in
the basis of falling factorials with Stirling numbers of the second
kind gives
\begin{align*}
 i^j&=\sum_{\ell=0}^j S(j,\ell)\,\ell!\binom{i}{\ell},\\
 T_j(x)&=\sum_{\ell=0}^j S(j,\ell)\,\ell!\binom{x}{\ell+1}
       =\sum_{\ell=0}^j S(j,\ell)
             \frac{x(x-1)\cdots(x-\ell)}{\ell+1}.
\end{align*}
The second equality follows by summing Pascal's identity. Thus
every coefficient of $c_jT_j$ has valuation at least
\[
 b_p(j)=j+1-v_p(j)-\lfloor\log_p(j+1)\rfloor .
\]
This bound tends to infinity. For $j=1,2,3$ it is at least two,
including $p=3$. For $j\ge4$ the same inequality follows from
$2\log_3(j+1)\le j-1$, checked at $4$ and then by differentiation.
Consequently
\[
 \ell(x)=c_0x+\sum_{j\ge1}c_jT_j(x)\in p\Zp\langle x\rangle,
 \qquad \ell(x)\equiv c_0x\pmod{p^2}.
\]
The exponential converges here since $p$ is odd. At each
nonnegative integer $k$ the sum telescopes to
$\ell(k)=\sum_{i=0}^{k-1}\log V(i)$, so $\exp\ell(k)=L(pk)$.
Continuity yields $\exp\ell(x)=L(px)$ on $\Zp$. Two restricted
series agreeing there are equal as series. Indeed, if a nonzero
difference has lowest nonzero coefficient in degree $m$, dividing
by $x^m$ and taking $x=p^r\to0$ contradicts the nonzero constant
term. Hence all subsequent identities are coefficientwise.
The exponential is congruent to $1+c_0x$ modulo $p^2$ because
$j-v_p(j!)\ge2$ for $j\ge2$. Integer shifts use the functional
equation, multiplying by constants and factors $px+b$ or their
inverses with $b$ a unit. Such factors have the same affine
property, as do their products.

\smallskip
\emph{Step 3. Reflection and the cubic approximation.}
Each of the sets $\mathcal D$ and $\{1,\ldots,p-1\}$ is invariant
under $a\mapsto p-a$. Thus $V(-x-1)=V(x)$. The function
$-\ell(-x)$ has value zero at zero and satisfies the same equation
\[
 \ell(x+1)-\ell(x)=\log V(x)
\]
as $\ell(x)$. Its values therefore agree with $\ell$ on the
nonnegative integers. By continuity and the preceding uniqueness
argument, $\ell$ is odd as a restricted power series.

For $p\ge5$ we have $b_p(j)\ge4$ for $j\ge3$. This follows by
inspection at $3,4,5$ and from $2\log_5(j+1)\le j-3$ at $j\ge6$.
Consequently
\[
 \ell(x)\equiv c_0x+\frac{c_1}2(x^2-x)
              +\frac{c_2}{6}(2x^3-3x^2+x)\pmod{p^4}.
\]
The quadratic coefficient vanishes by oddness, giving
$c_1\equiv c_2\pmod{p^4}$. Since $v_p(c_2)\ge3$, the linear
coefficient is $c_0$ modulo $p^3$ and the cubic coefficient is
divisible by $p^3$. This proves the asserted form.
\end{proof}

For later use we record the expansion after a shift $0\le d\le h$.
All the factors in this range are units. The functional equation
gives an exact identity
\[
 \frac{L(px+d)}{w_d}
 =L(px)\prod_{i=1}^d
      \frac{1+px/(i-1/2)}{1+px/i}.
\]
For $p\ge5$ its logarithm is congruent modulo $p^4$ to
\begin{align*}
 \ell(x)
 &+px\sum_{i=1}^d\big((i-1/2)^{-1}-i^{-1}\big)\\
 &+\frac{p^2x^2}{2}\sum_{i=1}^d\big(i^{-2}-(i-1/2)^{-2}\big)\\
 &+\frac{p^3x^3}{3}\sum_{i=1}^d\big((i-1/2)^{-3}-i^{-3}\big).
\end{align*}
Indeed $j-v_p(j)\ge4$ for $j\ge4$. Exponentiation after
multiplication by $n$ retains only degrees at most three at this
precision. The $j$th exponential term for $j\ge4$ has valuation at
least $j-v_p(j!)\ge4$, including $p=j=5$. For the terms of index at most three the factorials are units, and each monomial of degree at least four carries a factor $p^4$.

\subsection{Symmetrizing the digit operator}
We will separate an index into a multiple of $p$ and a digit
between $-h$ and $h$. For a negative digit $d$ in $pk+d$, the
weight acquires an extra factor $pk$ before taking the $n$th power. For $u\in R^\times$ define the following
$R$-linear maps on $\mathcal A$.
\begin{align*}
 (U_u H)(x)&=\sum_{d=0}^h u^d L(px+d)^nH(px+d),\\
 (B_u H)(x)&=\sum_{d=-h}^{-1}u^d L(px+d)^nH(px+d),\\
 (T_u H)(x)&=(U_uH)(x)+p^nx^n(B_uH)(x),\\
 S_u&=\tfrac12\big(T_u+\varepsilon u^h J T_{1/u}J\big).
\end{align*}
The notation $U_u$ refers to an operator, whereas $U(t)$ in
\eqref{eq:cong} is a scalar. For a restricted series $H$ the binomial
expansion gives
\[
 H(px+d)\equiv H(d)+p x H'(d)\pmod{p^2\mathcal A}.
\]
This follows first for a polynomial and then by taking the limit
of its truncations. Lemma~\ref{lem:gamma} and $n\ge2$ show that
$T_uH$ and $S_uH$ are affine modulo $p^2$ with slopes in $pR$.
The definition of $S_u$ gives the exact identity
\[\tag{2}\label{eq:reflect}
 JS_u=\varepsilon u^h S_{1/u}J.
\]
In fact, expanding the right side gives
$\tfrac12(\varepsilon u^h T_{1/u}J+JT_u)$.

To compute the reflected operator before averaging, use the two
gamma reflection formulas with arguments $-y$ and $1/2-y$. This gives
\[
 \frac{L(Jy)}{L(y)}
 =\frac{\Gamma_p(-y)\Gamma_p(1+y)}
        {\Gamma_p(1/2-y)\Gamma_p(1/2+y)}
 =(-1)^{a_0(-y)-a_0(1/2-y)} .
\]
For $y=px+d$ the representative of $-y$ is $p-d$ when
$0\le d\le h$ and $-d$ when $-h\le d<0$. That of $1/2-y$ is
$h+1-d$ in both ranges. Thus the sign is $(-1)^h$ for
nonnegative digits and $(-1)^{h+1}$ for negative digits.

Inside $JT_{1/u}J$ the argument of $H$ is
$J(pJx+d)=px+h-d$. For $d\ge0$ the change $d'=h-d$ permutes the
nonnegative digits. The gamma sign to the power $n$ cancels
$\varepsilon$, and $u^hu^{-d}=u^{d'}$. For $d<0$ put
$d'=h-p-d$. This permutes the negative digits and gives
\[
 px+h-d=p(x+1)+d',\qquad u^{h-d}=u^p u^{d'}.
\]
The factor $(Jx)^n=(-1)^n(x+1/2)^n$ supplies the additional sign,
and $\varepsilon(-1)^{n(h+1)}(-1)^n=1$. We have proved
\[\tag{3}\label{eq:carry}
 (\varepsilon u^h JT_{1/u}JH)(x)
  =(U_uH)(x)+p^nu^p(x+1/2)^n(B_uH)(x+1).
\]
In particular $S_uH\equiv U_uH\pmod{p^n\mathcal A}$. We need
higher precision after applying the moment functional $E_M$,
which is the point of the next lemma.

\begin{lemma}[Descent with a carry]\label{lem:descenso}
For $M=mp^r$, $m=1,3$, $r\ge0$, $u\in R^\times$ and
$H\in\mathcal A$,
\[\tag{4}\label{eq:digit}
 E_{pM}(u,H)\equiv E_M(u^p,S_uH)\pmod {p^{2r+2}}.
\]
\end{lemma}

\begin{proof}
\emph{First descent.}
Since $(pM-1)/2=pK+h$, each index of $E_{pM}$ has a unique
expression $j=pk+d$, $-h\le d\le h$, $0\le k\le K$, with $d<0$
excluded at $k=0$. Use the product for $W_{pM}(j)$ and first
consider
\[
 w_j=\prod_{i=1}^j\frac{i-1/2}{i}.
\]
The numerator factors divisible by $p$ are precisely $p(i'-1/2)$
for $1\le i'\le k$. Indeed, the corresponding indices are
$pi'-h$, the last of which is $pk-h\le j$ if $k\ge1$, while
the next is $pk+h+1>j$. The denominator has $k$ multiples of $p$
for $d\ge0$ and $k-1$ for $d<0$. Removing all these factors leaves
$L(j)$ by the gamma functional equation. The ratio of the
removed factors is
\[
 \frac{p^k(1/2)_k}{p^kk!}=w_k
 \quad(d\ge0),\qquad
 \frac{p^k(1/2)_k}{p^{k-1}(k-1)!}=pk\,w_k
 \quad(d<0).
\]
In the correction product for $W_{pM}(j)$ the factors with
$p\mid 2i-1$ give exactly
$\prod_{i'=1}^k(1-M^2/(2i'-1)^2)$. Each remaining factor is
one modulo $p^{2r+2}$, since its denominator is a unit and
$v_p(pM)\ge r+1$. Grouping the first product with $w_k$ before
reducing yields the integer $W_M(k)$. We obtain
\[
 W_{pM}(pk+d)\equiv W_M(k)L(pk+d)
       \begin{cases}1&d\ge0,\\pk&d<0\end{cases}
       \pmod {p^{2r+2}} .
\]
Take the $n$th power and use $u^{pk+d}=(u^p)^ku^d$. The negative
digit terms at $k=0$ may be inserted with coefficient zero. Summing
now gives $E_{pM}(u,H)\equiv E_M(u^p,T_uH)\pmod {p^{2r+2}}$.

\smallskip
\emph{Comparing the two carry terms.}
Write $v=u^p$ and $D=B_uH$. In the moment of $T_uH$ the contribution
of the carry is
\[
 p^n\sum_{j=1}^K v^j\big(jW_M(j)\big)^nD(j).
\]
Put $j=k+1$ and append the zero term at $k=K$. The ratio identity
of Section~\ref{sec:cartier} gives
\[
 (k+1)W_M(k+1)
  =(k+1/2)\left(1-\frac{M^2}{(2k+1)^2}\right)W_M(k).
\]
This identity holds even at $k=K$, where $2K+1=M$. Subtracting the
carry contribution of \eqref{eq:carry} therefore gives
\[
 p^n\sum_{k=0}^K v^{k+1}W_M(k)^n D(k+1)(k+1/2)^n
 \left[\left(1-\frac{M^2}{(2k+1)^2}\right)^n-1\right].
\]
If $p\ge5$, then $2k+1\le M\le3p^r<p^{r+1}$. When $p=3$,
$M$ equals $3^r$ or $3^{r+1}$. In all cases
$v_p(2k+1)\le v_p(M)$, whence $X=M^2/(2k+1)^2\in\Zp$.
Factor $(1-X)^n-1=-X\sum_{i=0}^{n-1}(1-X)^i$. The denominator
disappears because
\[
 (k+1/2)^n X=\frac{M^2}{4}(k+1/2)^{n-2}.
\]
Each summand including the outside factor belongs to
$p^{n+2r}R\subseteq p^{2r+2}R$. Thus both operators being averaged
give the same moment at the required precision. Since $2$ is a unit,
their average does as well.
\end{proof}

\begin{example}[A negative digit at the smallest prime]\label{ex:carry}
Take $p=3$ and $M=3$ with $m=3$ and $r=0$. The indices
$0,1,2,3,4$ of $E_9$ have pairs $(k,d)$ given by
$(0,0),(0,1),(1,-1),(1,0),(1,1)$. At $j=2$, the numerator
$3/2$ is removed from $w_2$ in forming $L(2)$, whereas neither
$1$ nor $2$ is removed from the denominator. Thus $L(2)=1/4$.
The carry formula gives
\[
 W_9(2)=16\binom64=240,\qquad
 3W_3(1)L(2)=-3,\qquad 240-(-3)=3^5.
\]
In particular these weights agree modulo $3^2$. Omitting the factor
$3$ would give $-1$, already incorrect modulo $3$.
\end{example}

\section{The determinant and the inversion identity}\label{sec:reflex}

\subsection{Transport of congruences through all heights}
For $u=z^j$ with $j\in\mathbb Z\setminus\{0\}$ let
$\mathcal N(u)$ be the $R$-submodule of $\mathcal A$ defined by
\[
 E_{mp^r}(u,H)\in p^{2r+2}R
 \qquad(m=1,3,\ r\ge0).
\]
The substitution $u\mapsto u^p$ keeps us in this class, and the
reduction of each such $u$ is transcendental over $\Fp$.
Define the ordered products
\[
 \mathcal P_0(u)=\mathrm{id},\qquad
 \mathcal P_r(u)=S_{u^{p^{r-1}}}\cdots S_{u^p}S_u\quad(r\ge1).
\]
Here $\mathcal P_1(u)=S_u$. Each successive operator acts on the
left.

\begin{lemma}[Transport]\label{lem:transport}
If $H$ is affine modulo $p^2\mathcal A$, then
\[\tag{5}\label{eq:transfer}
 H\in\mathcal N(u)\quad\Longleftrightarrow\quad
 \mathcal P_r(u)H\in p^{2r+2}\mathcal A
 \quad\text{for all }r\ge0.
\]
In particular,
\[\tag{6}\label{eq:transport-j}
 H\in\mathcal N(u)\quad\Longrightarrow\quad JH\in\mathcal N(1/u).
\]
\end{lemma}
\begin{proof}
Let $\mathcal N_d(u)$ impose only the tests of heights $0$ through
$d$. Suppose $H\equiv A+Bx\pmod {p^2\mathcal A}$. By
Example~\ref{ex:zero}, the two tests at height zero give
$A\equiv0$ and $A+B\equiv0\pmod{p^2}$. Conversely, if $A,B$
are zero modulo $p^2$, both tests hold. Thus the initial condition
is precisely $H\in p^2\mathcal A$.

Write $H=p^2K$. At height $r+1$ one needs
\[
 p^2 E_{mp^{r+1}}(u,K)\in p^{2r+4}R.
\]
After division by $p^2$, \eqref{eq:digit} replaces the moment by
$E_{mp^r}(u^p,S_uK)$ modulo exactly $p^{2r+2}$. Consequently for
$d\ge1$,
\[
 H\in\mathcal N_d(u)
 \ \Longleftrightarrow\
 H=p^2K\text{ for some }K\in\mathcal A
 \text{ with }S_uK\in\mathcal N_{d-1}(u^p).
\]
The series $S_uK$ is affine modulo $p^2$ and
$\mathcal P_r(u^p)S_uK=p^{-2}\mathcal P_{r+1}(u)H$.
Induction proves the finite version of \eqref{eq:transfer}. Taking
all $d$ proves the stated equivalence. Dividing by $p^2$ before
each use of descent is what preserves the precision at every step.

Finally, iterating \eqref{eq:reflect} gives
\[
 J\mathcal P_r(u)
  =\varepsilon^r u^{h(1+p+\cdots+p^{r-1})}\mathcal P_r(1/u)J
 \qquad(r\ge1).
\]
The scalar is a unit, and $J$ preserves each $p^k\mathcal A$ and
affineness modulo $p^2$. Thus \eqref{eq:transfer} yields
\eqref{eq:transport-j}.
\end{proof}

\subsection{Independence over the generic ring}
For $H,K\in\mathcal A$ consider
\[
 \Delta_r(u;H,K)=
 \det\begin{pmatrix}
 E_{p^r}(u,H)&E_{p^r}(u,K)\\
 E_{3p^r}(u,H)&E_{3p^r}(u,K)
 \end{pmatrix}.
\]
The two moments individually have integral values. We now measure the
exact loss in solving a system involving both.

\begin{lemma}[Determinant valuation]\label{lem:det}
For $u=z^j$ with $j\ne0$ and all $r\ge0$,
\[\tag{7}\label{eq:det}
 \Delta_r(u;H,K)\in p^rR\quad(H,K\in\mathcal A),
 \qquad v_p\big(\Delta_r(u;1,x)\big)=r .
\]
\end{lemma}
\begin{proof}
At $r=0$ all entries are integral and the determinant for $1,x$
equals $(-4)^nu$, a unit. For $r\ge1$, entrywise descent gives
\[
 \Delta_r(u;H,K)\equiv
    \Delta_{r-1}(u^p;S_uH,S_uK)\pmod{p^{2r}}.
\]
Assume both assertions at $r-1$ for all the allowed parameters.
Write $S_uH=a+pH_1'$ and $S_uK=b+pK_1'$ with $a,b\in R$
and $H_1',K_1'\in\mathcal A$. In the determinant on the right
the two constant columns give zero. The other three terms, by
alternating bilinearity, are
\begin{align*}
 &pa\Delta_{r-1}(u^p;1,K_1')
 -pb\Delta_{r-1}(u^p;1,H_1')\\
 &\hspace{35mm}{}+p^2\Delta_{r-1}(u^p;H_1',K_1').
\end{align*}
Each is divisible by $p^r$, which proves the general bound.

For the special columns use their expansions one order further,
\[
 S_u1\equiv A+p b x,\qquad S_ux\equiv C+p d x
       \pmod {p^2\mathcal A}.
\]
Any determinant involving an error term is in
$p^2p^{r-1}R=p^{r+1}R$. Since $2r\ge r+1$, we obtain
\[
 \Delta_r(u;1,x)
   \equiv p(Ad-Cb)\Delta_{r-1}(u^p;1,x)\pmod {p^{r+1}}.
\]
It remains to see that $Ad-Cb$ is a unit. This step must be made
before evaluation at a residue disc. By \eqref{eq:carry},
$S_u\equiv U_u\pmod {p^2}$ on $\mathcal A$. For $0\le i\le h$
put $L(px+i)^n\equiv w_i^n+p\lambda_i x\pmod{p^2}$ with
$\lambda_i\in\Zp$. Comparing constant and linear coefficients gives
\[
 \begin{array}{ll}
 A\equiv\sum_{i=0}^h w_i^n u^i,&
 b\equiv\sum_{i=0}^h\lambda_i u^i,\\[2pt]
 C\equiv\sum_{i=0}^h i w_i^n u^i,&
 d\equiv\sum_{i=0}^h(w_i^n+i\lambda_i)u^i
 \end{array}
 \pmod p.
\]
These are polynomials in $\bar u$ over $\Fp$. Their constant
coefficients give $[u^0](Ad-Cb)=1\cdot1-0\cdot\bar\lambda_0=1$.
Since $\bar u$ is transcendental, the polynomial cannot vanish
there. The right side in the determinant congruence has valuation
exactly $r$ by induction, proving \eqref{eq:det}.
\end{proof}

\begin{lemma}[Uniqueness of the scalar and the shift]\label{lem:unicidad}
Let $c,c'\in R^\times$ and $\alpha,\beta\in pR$. If
$c e^{\alpha x}-c'e^{\beta x}\in\mathcal N(u)$, then $c=c'$ and
$\alpha=\beta$.
\end{lemma}
\begin{proof}
Put $\delta=\alpha-\beta$. Without dividing by $\delta$, write
\[
 c e^{\alpha x}-c'e^{\beta x}
   =(c-c')H+c\delta K,\quad
 H=e^{\beta x},\qquad
 K=e^{\beta x}\sum_{k\ge1}\frac{\delta^{k-1}x^k}{k!}.
\]
The two series belong to $\mathcal A$ and reduce to $1$ and $x$.
Indeed for $k\ge2$ the summand before multiplication by
$e^{\beta x}$ has coefficient of valuation at least
$k-1-v_p(k!)\ge(k-1)(p-2)/(p-1)>0$, using
$v_p(k!)\le(k-1)/(p-1)$. The lower bound tends to infinity.

Writing $H=1+pH'$ and $K=x+pK'$ and expanding the determinant,
the general bound of \eqref{eq:det} gives
\[
 \Delta_r(u;H,K)\equiv\Delta_r(u;1,x)\pmod{p^{r+1}},
\]
so its valuation is $r$. Let $D_r$ be the matrix defining the
determinant on the left. By the two moment conditions
\[
 D_r\binom{c-c'}{c\delta}\in p^{2r+2}R^2.
\]
Multiply by the adjugate, whose entries are integral. Division by
the determinant then gives $c-c',c\delta\in p^{r+2}R$ for every
$r\ge0$. Separation and invertibility of $c$ prove both equalities.
\end{proof}

\subsection{Recovering the inverted parameter}
\begin{proof}[Proof of Theorem~\ref{th:inv}]
Write
\[
 \tau=(a/s(t))^2,\qquad
 \alpha=\log(\tau/z^p),\qquad c=\varepsilon U(t)t/s(t).
\]
The relation $s(t)\equiv t^p\pmod p$ and $a^p\equiv a\pmod p$
give $\tau/z^p\in1+pR$, so $\alpha\in pR$. All factors of $c$
are units in $R$.

Let $M=mp^r$ with $m=1,3$ and $K=(M-1)/2$. The reversed polynomial
identities give
\begin{align*}
 P_{pM}(t)&=t^{-1}(-1)^{n(pM-1)/2}E_{pM}(z,1),\\
 P_M(s(t))&=s(t)^{-1}(-1)^{nK}E_M(\tau,1).
\end{align*}
The ratio of the signs is $(-1)^{nhM}=\varepsilon$ since $M$ is
odd. Substitute in \eqref{eq:cong} and then apply \eqref{eq:digit}.
For every height we get
\[
 E_M(z^p,S_z1)\equiv E_{pM}(z,1)
       \equiv c E_M(\tau,1)
       =c E_M(z^p,e^{\alpha x})\pmod{p^{2r+2}}.
\]
The equality uses $\tau^j=(z^p)^j e^{\alpha j}$ for each summation
index $j$. Equivalently,
\[
 H=S_z1-c e^{\alpha x}\in\mathcal N(z^p).
\]
The series $H$ is affine modulo $p^2$, since
$e^{\alpha x}\equiv1+\alpha x\pmod {p^2}$ for odd $p$.

The coefficients of $W_M$ and of the local gamma expansions are
fixed by $\iota$. Hence $\iota(S_z1)=S_{1/z}1$ and
$\iota E_M(u,H)=E_M(\iota u,\iota H)$. Thus
$\iota H\in\mathcal N(z^{-p})$. By \eqref{eq:transport-j} we may
apply $J$ and return to $\mathcal N(z^p)$. Using
\eqref{eq:reflect} and $Jx=-1/2-x$ we obtain
\begin{align*}
 \varepsilon z^h J\iota H
  &=\varepsilon z^h JS_{1/z}1
       -\varepsilon z^h\iota(c)e^{-\iota(\alpha)/2}e^{-\iota(\alpha)x}\\
  &=S_z1-c'e^{\beta x}\in\mathcal N(z^p),\\
 c'&=\varepsilon z^h\iota(c)e^{-\iota(\alpha)/2},
       \qquad\beta=-\iota(\alpha).
\end{align*}
Subtract the two relations. Lemma~\ref{lem:unicidad} applies since
$c'$ is a unit and $\beta\in pR$. In particular $\alpha=-\iota(\alpha)$.

Exponentiating and using $z\iota(z)=1$ gives
\[
 1=e^\alpha e^{\iota(\alpha)}
 =\frac{\tau\,\iota(\tau)}{(z\iota(z))^p}
 =\frac{a^4}{s(t)^2s(I(t))^2}.
\]
As $R$ is a domain, $s(t)s(I(t))=\pm a^2$. Reduction modulo $p$
gives $(tI(t))^p\equiv a^2$, and $p$ is odd, so the sign is positive.

Finally $I$ induces an isomorphism between $R_b$ and $R_{I(b)}$,
since it exchanges their localizations and has order two. If
$s\in R_b$, then $\bar s(\bar b)=\bar b^p\ne0$ makes $s$ a unit
there. Now $\iota s=a^2/s\in R_b$, so applying $\iota$ gives
$s\in R_{I(b)}$. The converse follows by interchanging the discs.
For $b=\pm a$ the inversion identity therefore holds in $R_b$
whenever $s$ belongs to it. Evaluation at its fixed point yields
$s(b)^2=b^2$, and $s(b)\equiv b^p\equiv b\pmod p$ selects $s(b)=b$.
All determinant divisions took place before specialization.
\end{proof}

\section{Detecting singular residue discs}\label{sec:necessary}

Throughout this section and the next let $n\ge4$. We denote the centre of a unit disc by $t_*\in\Zp^\times$ and put
\[
 z_*=(\bar a/\bar t_*)^2\in\Fp^\times .
\]
We write $H_i(t_*)$ for $H_i(\bar t_*)$. In the field $\Fp(t)$ the function $z-z_*$ is a uniformizer at $\bar t_*$. Indeed,
\[
 z-z_*=-\frac{\bar a^2(t-\bar t_*)(t+\bar t_*)}{t^2\bar t_*^2},
 \qquad \frac{dz}{dt}=-\frac{2z}{t}.
\]
Thus the order of a rational function of $z$ at $z_*$ is also its order as a function of $t$ at $\bar t_*$. In particular a pole in the $z$-coordinate obstructs membership in the local ring in the $t$-coordinate.

\begin{proposition}\label{prop:nec}
For $p\ge5$ and $n\not\equiv3\pmod p$, every unit disc satisfies
\[
 s\in R_{t_*}\quad\Longleftrightarrow\quad H_1(t_*)H_2(t_*)\ne0.
 \tag{8}\label{eq:ordinarity}
\]
This equivalence also holds for $p=3$ and all $n\ge4$. For $p\ge5$ and $n\equiv3\pmod p$, it holds whenever the polynomial $N$ defined in \eqref{eq:num} is nonzero.
\end{proposition}

The sufficiency in \eqref{eq:ordinarity} follows from \cite[Theorem~7.15]{BV} by mapping the ordinary base into $R_{t_*}$. For necessity we extract information successively from the linear, quadratic and cubic terms of the digit operator. The reason to keep two independent moments is that they detect both coefficients of an affine function even after the loss of precision caused by a division by $p$.

\subsection{An estimate stable under division by powers of \texorpdfstring{$p$}{p}}

For $u=z^i$ with $i\ne0$ define $\mathcal L(u)$ to consist of those $H\in\mathcal A$ for which a constant $c_H$ exists with
\[
 v_p E_{mp^r}(u,H)\ge 2r-c_H
 \qquad(m=1,3,\ r\ge0).
\]
This $R$-module contains $\mathcal N(u)$. If $p^jK\in\mathcal L(u)$ and $K\in\mathcal A$, we can use $c_{p^jK}+j$ as a constant for $K$. Also \eqref{eq:digit} gives
\[
 E_{mp^r}(u^p,S_uH)
 =E_{mp^{r+1}}(u,H)+O(p^{2r+2}),
\]
so $S_u\mathcal L(u)\subseteq\mathcal L(u^p)$. Here and below an error $O(p^j)$ lies in the ideal generated by $p^j$ of the indicated integral ring.

\begin{lemma}\label{lem:affine-detection}
Let $a_0,a_1\in R$, $V\in\mathcal A$ and $k\ge0$. Then
\[
 H=a_0+a_1x+p^kV\in\mathcal L(u)
 \quad\Longrightarrow\quad a_0,a_1\in p^kR.
 \tag{9}\label{eq:affine}
\]
In particular,
\[
 K\in\mathcal L(u)\quad\Longrightarrow\quad S_uK\in p^2\mathcal A .
 \tag{10}\label{eq:saturated}
\]
\end{lemma}
\begin{proof}
The second column of $\Delta_r(u;H,x)$ is integral, whereas its first has both entries in $p^{2r-c_H}R$. By bilinearity,
\[
 a_0\Delta_r(u;1,x)=\Delta_r(u;H,x)-p^k\Delta_r(u;V,x).
\]
The two terms on the right have valuations at least $2r-c_H$ and $k+r$, respectively, by the definition of $\mathcal L$ and \eqref{eq:det}. Choose $r\ge k+c_H$. Since the determinant on the left has valuation exactly $r$ before multiplication by $a_0$, this gives $v_p(a_0)\ge k$. With $\Delta_r(u;1,H)$ in place of $\Delta_r(u;H,x)$ we obtain the same bound on $a_1$. Finally, $S_uK\in\mathcal L(u^p)$ is affine modulo $p^2$ by the digit interpolation lemma. Apply \eqref{eq:affine} with $k=2$ and $u^p$ in place of $u$.
\end{proof}

Use the notation from the proof of Theorem~\ref{th:inv},
\[
 \begin{gathered}
 \tau=(a/s)^2,\qquad \alpha=\log(\tau/z^p),\qquad c=\varepsilon U t/s,\\
 H=S_z1-c e^{\alpha x}\in\mathcal N(z^p)\subseteq\mathcal L(z^p).
 \end{gathered}\tag{11}\label{eq:discrepancy}
\]
In particular $\alpha\in pR$ and $c\in R^\times$. Suppose that $s\in R_{t_*}$. Its reduction $t^p$ has nonzero value at $\bar t_*$, hence $s$ is a unit of $R_{t_*}$. The quotient $\tau/z^p$ reduces to $1$ there, so $\alpha\in pR_{t_*}$. Whenever $\alpha\in p^j R$, saturation gives $\alpha/p^j\in R_{t_*}$. We will apply this repeatedly. We do not assume that the scalar $c$ extends to the disc.

\subsection{The two Hasse--Witt determinants and a pair of moment equations}\label{sec:det}

Let $\theta=z\,d/dz=-\tfrac12 t\,d/dt$ and $h=(p-1)/2$. For $0\le d\le h$ put
\[
 \begin{aligned}
 D_d&=\frac{\log V(0)}p+
       \sum_{i=1}^d\left(\frac1{i-1/2}-\frac1i\right),\\
 K_d&=\sum_{i=1}^d\left(\frac1{i^2}-\frac1{(i-1/2)^2}\right).
 \end{aligned}
\]
Here $V$ is the unit quotient in Lemma~\ref{lem:gamma}. Each denominator in the sums is a $p$-adic unit. We have $K_0=0$, $K_1=-3$ and $D_1-D_0=1$. Define polynomials over $\Fp$, with reduction of the coefficients understood, by
\[
 \begin{gathered}
 A(z)=\sum_{d=0}^h w_d^n z^d,\qquad
 B(z)=\sum_{d=0}^h w_d^n nD_d z^d,\\
 \Delta=A^2+A\theta B-B\theta A .
 \end{gathered}\tag{12}\label{eq:polynomials}
\]
The polynomial $\Delta$ is distinct from the two-column determinants $\Delta_r$. Its constant term is $1$, and its degree is at most $2h=p-1$.

The shift in the functional equation of $\Gamma_p$ gives the exact identity
\[
 L(px+d)=w_d L(px)
  \prod_{i=1}^d\frac{1+px/(i-1/2)}{1+px/i}.
\]
In Lemma~\ref{lem:gamma}, the terms other than $x\log V(0)$ in $\log L(px)$ vanish modulo $p^2$. Thus
\[
 L(px+d)^n\equiv w_d^n(1+pnD_dx)\pmod{p^2}.
\]
The negative digits in \eqref{eq:carry} have a factor $p^n$. Consequently $S_z1$ has constant term reducing to $A$ and its linear coefficient divided by $p$ reduces to $B$. The bound $j-v_p(j!)\ge2$ for $j\ge2$ and odd $p$ gives $e^{\alpha x}\equiv1+\alpha x\bmod p^2$. By \eqref{eq:affine} applied to \eqref{eq:discrepancy},
\[
 \bar c=A,\qquad A\,\overline{\alpha/p}=B.
\]
All divisions by $A$ at this stage take place in the generic field $\Fp(t)$.

\begin{lemma}\label{lem:hasse-formulas}
In $\Fp(t)$ one has
\[
 H_1=\varepsilon z^{-h}A,\qquad H_2=z^{-2h}\Delta .
 \tag{13}\label{eq:hw-polys}
\]
If $s\in R_{t_*}$ then $B/A$ and $\Delta/A^2$ are regular at $z_*$.
\end{lemma}
\begin{proof}
To identify $\bar U$, reduce the following identity of cusp expansions modulo $p$,
\[
 \frac1{f_t(\mathbf x)}
 \equiv \frac{f_t(\mathbf x)^{p-1}}{f_{t^p}(\mathbf x^p)} .
\]
The denominator contributes only exponents divisible by $p$ in each coordinate. All exponents of the numerator are between $1-p$ and $p-1$. Hence the constant term factors and $F(t)\equiv H_1 F(t^p)$. Since $s\equiv t^p$, this gives $\bar U=H_1$. Equivalently, \eqref{eq:cong} with $M=1$ gives the same reduction. From $c=\varepsilon U t/s$ we get
\[
 A=\varepsilon H_1 t^{1-p}=\varepsilon H_1 z^h,
\]
using $\bar a^{p-1}=1$.

For the second determinant first differentiate the logarithm in \eqref{eq:discrepancy}. Since $t\,d\log z/dt=-2$ and $t\,d\log\tau/dt=-2ts'/s$, we obtain
\[
 1+\theta(\alpha/p)=\frac{ts'}{p s}.
\]
Writing $W=F^2t\,d\log q/dt$ and differentiating $q(s)=q(t)^p$ at the cusp gives
\[
 \frac{W(s)}{F(s)^2}\frac{ts'}s
     =p\frac{W(t)}{F(t)^2},
 \qquad
 \frac{ts'}{p s}=\frac{W(t)}{W(s)}\,U^{-2}.
\]
The derivation on the rational localization preserves each $p^jR$ and extends by continuity to $R$. In the cusp expansion $W(s)\equiv W(t)^p$. By \cite[Proposition~7.9]{BV}, the reduction of $W^{1-p}$ is $H_2$. Reduction of the logarithmic derivative therefore yields
\[
 \frac{H_2}{H_1^2}
 =1+\theta(B/A)
 =\frac{A^2+A\theta B-B\theta A}{A^2}.
\]
The first identity of \eqref{eq:hw-polys} now gives the second. Finally, if $s$ extends, $\overline{\alpha/p}=B/A$ is regular by saturation. Differentiation preserves regularity on a unit disc, which proves the last assertion.
\end{proof}

In particular a zero of $A$ at which $\Delta$ is nonzero already excludes continuation. To deal with zeros of $\Delta$ we use \eqref{eq:saturated} at the next digit.

\begin{lemma}\label{lem:two-equations}
Suppose $K\in\mathcal L(z^p)$ and $\bar K=\sum_j k_jx^j$, where $k_j\in\Fp(t)$. Set $v=z^p$. Then
\[
 \begin{aligned}
 \sum_j k_j(\theta^j A)(v)&=0,\\
 \sum_j k_j\big(j\theta^{j-1} A+\theta^j B\big)(v)&=0 .
 \end{aligned}\tag{14}\label{eq:two-moments}
\]
The term $j\theta^{j-1} A$ is taken to be zero at $j=0$. The derivatives are applied to the polynomial argument before substituting $v$. In particular, if $\deg\bar K\le2$, then
\[
 k_1=-k_2\,\frac{\theta\Delta}{\Delta}(z^p).
 \tag{15}\label{eq:quadratic}
\]
\end{lemma}
\begin{proof}
The reduction $\bar K$ is a polynomial because the coefficients of $K$ tend to zero. The expansion of $K(px+d)$ is congruent to $K(d)+pxK'(d)$ modulo $p^2$ by the binomial theorem. After multiplication by the expansion of $L(px+d)^n$, the constant term modulo $p$ and the linear coefficient divided by $p$ modulo $p$ in $S_vK$ become
\[
 \sum_{d=0}^h w_d^n v^d \bar K(d),\qquad
 \sum_{d=0}^h w_d^n v^d\big(\bar K'(d)+nD_d\bar K(d)\big).
\]
Both vanish by \eqref{eq:saturated}. Insert $\bar K(d)=\sum k_jd^j$. The identity $\theta^j z^d=d^jz^d$ gives \eqref{eq:two-moments}, with the $k_j$ held fixed.

Multiply the second equation by $A(v)$ and subtract $B(v)$ times the first. The $k_0$ terms cancel. Before evaluation at $v$ the coefficients of $k_1$ and $k_2$ are
\[
 \begin{aligned}
 A(A+\theta B)-B\theta A&=\Delta,\\
 A(2\theta A+\theta^2 B)-B\theta^2 A
 &=\theta(A^2+A\theta B-B\theta A)=\theta\Delta .
 \end{aligned}
\]
This proves \eqref{eq:quadratic}, since $\Delta$ is nonzero in the function field.
\end{proof}

\subsection{The quadratic numerator for \texorpdfstring{$p\ge5$}{p at least 5}}\label{sec:pol}

Set $e=v_p(n)$ and $n_0=n/p^e$. Define three integral polynomials
\[
 \begin{aligned}
 A_*&=\sum_{d=0}^h w_d^n z^d,\qquad
 B_*=\sum_{d=0}^h w_d^n n_0D_d z^d,\\
 C_*&=\frac12\sum_{d=0}^h w_d^n
       (n_0K_d+p^e n_0^2D_d^2)z^d .
 \end{aligned}
\]
Their subscripts indicate lifts to $\Zp[z]$, not evaluation at a point. In particular $\bar A_*=A$ and $\overline{p^e}\bar B_*=B$. We claim
\[
 S_z1\equiv A_*+p^{e+1}B_*x+p^{e+2}C_*x^2\pmod {p^{e+3}}.
\]
Indeed Lemma~\ref{lem:gamma} and the shift formula give
\[
 \log(L(px+d)/w_d)\equiv pD_dx+\tfrac12p^2K_dx^2\pmod {p^3}.
\]
For clarity, the extra precision in the unshifted logarithm can also be seen directly. In each of the two lists of constants of $V$, pair $b$ and $p-b$. Then
\[
 b^{-1}+(p-b)^{-1}\equiv -p b^{-2}\pmod{p^2}.
\]
The sum of inverse squares over one representative of each pair reduces to half of $\sum_{u\in\Fp^\times}u^{-2}=0$ for $p\ge5$. The linear coefficient of $\log V$ is consequently in $p^3\Zp$, and the summation estimate in Lemma~\ref{lem:gamma} treats all higher terms.

Multiply the logarithm by $n=p^en_0$ and exponentiate. The quadratic term receives contributions from $n p^2 K_d/2$ and $(npD_d)^2/2$. Every exponential power of order $j\ge3$ has valuation at least $j(e+1)-v_p(j!)\ge e+3$, using $v_p(j!)\le(j-1)/(p-1)$. The negative digits vanish at the required precision because $n\ge e+3$ for $n\ge4$ and $p\ge5$. This proves the claim.

We next show $\alpha\in p^{e+1}R$. Otherwise let $j=v_p(\alpha)<e+1$. Since $j\ge1$, the terms of degree $i\ge2$ in $e^{\alpha x}$ have valuation at least $ij-v_p(i!)\ge j+1$. The function $H$ in \eqref{eq:discrepancy} is then affine modulo $p^{j+1}$ with linear coefficient $-c\alpha$ of valuation $j$, in contradiction to \eqref{eq:affine}. Put $\alpha=p^{e+1}b$. Since $2(e+1)\ge e+2$, \eqref{eq:affine} applied modulo $p^{e+2}$ yields
\[
 c\equiv A_*\pmod {p^{e+2}},\qquad B_*\equiv c b\pmod p,
 \qquad \bar b=\frac{\bar B_*}{A}.
\]
Thus $K=H/p^{e+2}$ belongs to $\mathcal L(z^p)$ and has reduction of degree at most two. Its linear and quadratic coefficients are
\[
 \begin{aligned}
 k_1&=\overline{(B_*-A_* b)/p},\\
 k_2&=\bar C_*-\frac{\overline{p^e}}2 A\bar b^2=\frac{N}{A},
 &N&=A\bar C_*-\frac{\overline{p^e}}2\,\bar B_*^{\,2}.
 \end{aligned}\tag{16}\label{eq:num}
\]
Here replacing $c$ by $A_*$ in the numerator of $k_1$ changes the quotient by a multiple of $p$. If $s$ extends, $b$ is regular by saturation. The numerator $B_*-A_*b$ then lies in $R_{t_*}\cap pR=pR_{t_*}$, so $k_1$ is also regular.

Suppose $\Delta(z_*)=0$. Its multiplicity $m$ satisfies $1\le m\le p-1$ since $\deg\Delta\le p-1$ and $\Delta(0)=1$. Write $\Delta=(z-z_*)^m E$ with $E(z_*)\ne0$. Then
\[
 \frac{\theta\Delta}{\Delta}=\frac{mz}{z-z_*}+\frac{\theta E}{E}.
\]
The first summand has a simple pole because $m z_*\ne0$ in $\Fp$. After substitution $z\mapsto z^p$ its pole has order $p$, since $z^p-z_*=(z-z_*)^p$. Equations \eqref{eq:quadratic} and \eqref{eq:num} force
\[
 \ord_{z_*}N\ \ge\ p+\ord_{z_*}A
\]
if $k_1$ is regular. This is impossible for a nonzero polynomial of degree at most $2h=p-1$.

The linear coefficient often detects $N\ne0$ immediately. Write $w_1^n=2^{-n}$. Using $K_0=0$ and $K_1=-3$, we compute in $\Fp$
\[
 \begin{aligned}
 [z]N
 &=\frac{2^{-n}}2\left(n_0(K_0+K_1)
       +p^e n_0^2(D_0^2+D_1^2-2D_0D_1)\right)\\
 &=\frac{2^{-n}n_0}{2}\big(-3+n(D_1-D_0)^2\big)
 =\frac{2^{-n}n_0}{2}(n-3).
 \end{aligned}
\]
The constant from Morita's function has cancelled. In particular the formula is nonzero for $n\not\equiv3\bmod p$, even when $p\mid n$. Together with Lemma~\ref{lem:hasse-formulas} this proves the assertions of Proposition~\ref{prop:nec} for $p\ge5$.

\subsection{Residual characteristic three}

For $p=3$ we have $h=1$ and $V(0)=5/8$. Thus $D_0\equiv(5/8-1)/3\equiv1$ and $D_1\equiv-1\bmod3$. Put $\eta=(-1)^n$. As $w_1=1/2\equiv-1$, formula \eqref{eq:polynomials} becomes
\[
 A=1+\eta z,\qquad B=n(1-\eta z),\qquad
 \Delta=A^2-2n\eta z=A^2+n\eta z .
\]
Every unit gives $z_*=1$. For odd $n$ we have $A(1)=0$ and $B(1)=2n$, which proves the obstruction if $3\nmid n$. If $3\mid n$, write $n=3^e n_0$. The logarithmic expansion modulo $9$, multiplied by $n$, still gives
\[
 S_z1\equiv A_*+3^{e+1}B_*x\pmod {3^{e+2}},
 \qquad \bar B_*=n_0(1-\eta z).
\]
Indeed all exponential powers of order $j\ge2$ have valuation at least $j(e+1)-v_3(j!)\ge e+2$, and $n\ge e+2$. The preceding proof using \eqref{eq:affine} now gives $\alpha\in3^{e+1}R$ and $\overline{\alpha/3^{e+1}}=\bar B_*/A$. Since $2n_0\ne0$ modulo $3$, this quotient has a pole.

For even $n$ we have $A(1)=2$ and $\Delta(1)=1+n$ in $\mathbb F_3$. The only case still to exclude is
\[
 n\equiv2\pmod3,\qquad n\text{ even},\qquad n\ge8.
\]
Here $\Delta=(1-z)^2$. To identify the obstruction one must keep the cubic term, since $v_3(3!)=1$.

\subsubsection{The logarithm at precision $27$}
Set $u=k(k+1)$. Directly from the two factors of $V$ we have
\[
 V(k)=\frac{9u+5/4}{9u+2}
 =1-\frac{3/4}{9u+2}.
\]
The coefficient of $u^m$ in $\log V(k)-\log V(0)$ is
\[
 \frac{(-1)^{m+1}9^m}{m}\big((4/5)^m-(1/2)^m\big).
\]
The parenthesis is divisible by $3$. For $m=1$ the coefficient is $27/10\equiv27/16\bmod81$. For $m\ge2$, summing $u^m$ discretely loses at most $\lfloor\log_3(2m+1)\rfloor$ powers of $3$ by Lemma~\ref{lem:gamma}. The remaining valuation is at least
\[
 2m+1-v_3(m)-\lfloor\log_3(2m+1)\rfloor\ge3.
\]
For instance $m=2,3$ give $4,5$, and for $m\ge4$ one can use $2\log_3(2m+1)\le2m-2$. The error in replacing $27/10$ by $27/16$ also vanishes after summation modulo $27$. Since $\sum_{k=0}^{x-1}k(k+1)=(x^3-x)/3$, we conclude, coefficient by coefficient, that
\[
 \log L(3x)\equiv x\log V(0)+\frac9{16}(x^3-x)\pmod {27}.
\]
For $d=1$, the additional term in $\log(L(3x+d)/w_d)$ is
\[
 \log(1+6x)-\log(1+3x)
 \equiv 3x-\frac{27}2x^2+63x^3\pmod {27}.
\]
Consequently the coefficient of $x$ divided by $3$ reduces to $D_d$, the quadratic term is zero modulo $27$, and the coefficient of $x^3$ divided by $9$ reduces to $1/16$ for $d=0$ and $1/16+7$ for $d=1$. These residues are exactly $D_0,D_1$.

After multiplying the logarithm by $n$ and exponentiating, the cubic coefficient divided by $9$ reduces to
\[
 nD_d+\frac{n^3D_d^3}{2}=0\quad\text{in }\mathbb F_3.
\]
The second summand comes from $3^3/3!=9/2$, and the two cancel since $a^3=a$ in $\mathbb F_3$. Terms of degree at least four vanish modulo $27$ by $j-v_3(j!)\ge3$ for $j\ge4$ and the divisibility of the cubic logarithmic term by $9$. The surviving quadratic coefficient of $S_z1$, divided by $9$, reduces to $n^2 A/2$, because $D_0^2=D_1^2=1$ modulo $3$.

\subsubsection{The principal part at $z=1$}
Write $b=\alpha/3$. From \eqref{eq:affine} and the affine approximation modulo $9$ we have $c\equiv A_*\bmod9$, $\bar b=B/A$ and $K=H/9\in\mathcal L(z^3)$. This time the cubic coefficient of the second exponential in \eqref{eq:discrepancy} survives. We obtain
\[
 k_2=\frac A2(n^2-\bar b^2),\qquad
 k_3=-\frac A2\bar b^3.
\]
To check regularity of $k_1$ under continuation, take $B^\dagger=[x]S_z1/3$, a Laurent polynomial integral at units by \eqref{eq:carry}. Then $k_1=\overline{(B^\dagger-A_*b)/3}$, which is regular by saturation.

In eliminating $k_0$ from \eqref{eq:two-moments}, the coefficient of $k_3$ before evaluation is
\[
 A(3\theta^2 A+\theta^3 B)-B\theta^3 A
 =A\theta B-B\theta A=\Delta-A^2,
\]
since $\theta^3=\theta$ on $\mathbb F_3[z]$. Thus
\[
 k_1=-k_2\frac{\theta\Delta}{\Delta}(z^3)
     -k_3\left(1-\frac{A^2}{\Delta}\right)(z^3).
 \tag{17}\label{eq:ternary}
\]
Let $r=1-z$. Then $A=2-r$, $B=nr$, $\Delta=r^2$ and $\theta\Delta/\Delta=z/r$. In particular,
\[
 \begin{aligned}
 k_2&=n^2+O(r),&
 k_3&=-\frac{n^3r^3}{2\cdot2^2}+O(r^4),\\
 \frac{\theta\Delta}{\Delta}(z^3)&=r^{-3}-1,&
 \left(1-\frac{A^2}{\Delta}\right)(z^3)
 &=-2^2 r^{-6}+O(r^{-3}).
 \end{aligned}
\]
Hence the coefficient of $r^{-3}$ on the right of \eqref{eq:ternary} is $-n^2-n^3/2=1$ in $\mathbb F_3$ when $n\equiv2\bmod3$. This contradicts regularity of $k_1$ and finishes the proof of Proposition~\ref{prop:nec}.

\section{The cubic obstruction}\label{sec:cubica}

\begin{proposition}\label{prop:cube}
Suppose $n\ge4$, $p\ge5$ and $n\equiv3\pmod p$. On a unit disc centred at $t_*$, the lift $s$ admits integral rational continuation if and only if $H_1(t_*)H_2(t_*)\ne0$.
\end{proposition}

The difficulty in this residue class is that the linear coefficient of $N$ vanishes. If $N$ is nonzero, Proposition~\ref{prop:nec} applies to the full polynomial. In what follows suppose
\[
 e=0,\qquad N=0,\qquad AC=B^2/2,\qquad C=\bar C_*,
\]
where the third equality is a polynomial identity. By Lemma~\ref{lem:hasse-formulas} we need only rule out a continuation at a zero $z_*$ of $\Delta$. We will show that such a continuation forces a polynomial identity incompatible with two low-degree coefficients for $p\ge11$. The primes $5,7$ will be treated by explicit factorizations.

\subsection{One further digit of the discrepancy}

By Lemma~\ref{lem:gamma}, the expansion of the nonnegative digits has the form
\[
 S_z1\equiv A_*+p B_*x+p^2 C_*x^2+p^3 D_*x^3\pmod {p^4}.
\]
The negative digits lie in $p^n\mathcal A\subseteq p^4\mathcal A$. For this section take $B_*$ to be the exact coefficient of $x$ in the nonnegative digits divided by $p$. This changes the previous $B_*$ by a multiple of $p^2$ because the coefficient of $x$ in $\log L(px)$ differs from $\log V(0)$ by a multiple of $p^3$. For $C_*$ we may keep the previous polynomial. Indeed, the quadratic logarithmic term of the unshifted factor vanishes by oddness, and the change of the linear coefficient affects its square only modulo $p^4$. The four starred polynomials have degree at most $h$ in $z$. Put $D=\bar D_*$.

Write $b=\alpha/p$. We know $c\equiv A_*\bmod p^2$ and $\bar b=B/A$. The coefficient of $x^2$ in $H$ modulo $p^3$, divided by $p^2$ and reduced, is
\[
 C-\frac{A}2\left(\frac BA\right)^2=0.
\]
The terms of degree at least three vanish modulo $p^3$, so \eqref{eq:affine} gives
\[
 H\in p^3\mathcal A,\qquad c\equiv A_*\pmod {p^3},
 \qquad A_*b\equiv B_*\pmod {p^2}.
\]
Apply \eqref{eq:two-moments} to $K=H/p^3$. Expanding $c\exp(pbx)$ shows that the nonconstant coefficients of $\bar K$ satisfy
\[
 \begin{aligned}
 k_1 &=\overline{(B_*-A_*b)/p^2},\\
 A k_2 &=\overline{(A_*C_*-(A_*b)^2/2)/p}
       =\overline{(A_*C_*-B_*^2/2)/p}=:P,\\
 A k_3 &=AD-\frac{A^2}6\left(\frac BA\right)^3
       =AD-\frac13 BC=:T .
 \end{aligned}
\]
In the second line, the difference of the squares belongs to $p^2R$, so it disappears even after division by $p$. In the third line $B^3/(6A)=BC/3$ follows from $AC=B^2/2$. As before $k_1$ is regular under the continuation hypothesis. Both $P$ and $T$ belong to $\Fp[z]$ and have degree at most $2h=p-1$. We prove $T\ne0$ in Section~\ref{sec:log}.

Define rational functions
\[
 L_1=\frac{\theta\Delta}{\Delta},\qquad
 M=\frac{A(3\theta^2 A+\theta^3 B)-B\theta^3 A}{\Delta},
 \qquad M_c=M+\frac34 L_1+\frac3{16}.
\]
Elimination in \eqref{eq:two-moments} gives the respective coefficients $\Delta$, $\theta\Delta$ and $\Delta M$ for $k_1,k_2,k_3$, all evaluated at $z^p$. Multiplication by $A(z)$ and substitution of $M=M_c-3L_1/4-3/16$ yield
\[
 A k_1=-(P-\tfrac34 T)L_1(z^p)-T M_c(z^p)+\tfrac3{16}T .
 \tag{18}\label{eq:cubic}
\]
In this formula $P,T$ are evaluated at $z$ and $L_1,M_c$ at $z^p$.

\subsection{Reflection separates the two numerators}

Write $S(z,x)=(S_z1)(x)$ and
\[
 \Psi(z,x)=\log\frac{S(z,x)}{S(z,0)} .
\]
The denominator is a generic unit because $A\ne0$ in the function field. The argument is in $1+p\mathcal A$, so the logarithm converges in the restricted series algebra. All powers of the logarithm expansion of order $j\ge4$ vanish modulo $p^4$ since $j-v_p(j)\ge4$ for $p\ge5$. Putting $b_1=B_*/A_*$, $b_2=C_*/A_*$ and $b_3=D_*/A_*$, we find
\[
 \Psi(z,x)\equiv
 p b_1x+p^2(b_2-b_1^2/2)x^2
 +p^3(b_3-b_1b_2+b_1^3/3)x^3\pmod {p^4}.
\]
The quadratic coefficient lies in $p^3R$ by $AC=B^2/2$. Dividing the quadratic and cubic coefficients by $p^3$ gives, after reduction,
\[
 \frac{P}{A^2},\qquad
 \frac DA-\frac{BC}{A^2}+\frac{B^3}{3A^3}
 =\frac{AD-BC/3}{A^2}=\frac{T}{A^2}.
\]
By \eqref{eq:reflect} applied to $1$, $S(1/z,x)=\varepsilon z^{-h}S(z,Jx)$. The factor $\varepsilon z^{-h}$ cancels in the quotient defining $\Psi$. We obtain
\[
 \Psi(1/z,x)=\Psi(z,Jx)-\Psi(z,J0),\qquad Jx=-\tfrac12-x .
\]
Composition with $J$ is integral and preserves congruences in $\mathcal A$. In the coordinate $X=x+1/4$, this involution takes $X$ to $-X$. In particular
\[
 x^3=(X-\tfrac14)^3=X^3-\tfrac34 X^2+\tfrac3{16}X-\tfrac1{64}.
\]
Comparing the coefficients of $X^2,X^3$ after division by $p^3$ shows that
\[
 \frac{P-3T/4}{A^2}\ \text{is invariant under }z\mapsto1/z,\qquad
 \frac{T}{A^2}\ \text{changes sign}.
\]

Now assume $T\ne0$ and $\Delta(z_*)=0$. The function $L_1$ has a simple pole at $z_*$ by the multiplicity calculation in Section~\ref{sec:pol}. If $M_c$ has a pole of order at least two there, then $T M_c(z^p)$ has pole order at least $2p-(p-1)=p+1$. No other term of \eqref{eq:cubic} can have a pole of order greater than $p$, so this is impossible.

Otherwise $M_c/L_1$ is regular at $z_*$. Set $\lambda=(M_c/L_1)(z_*)$, which belongs to $\Fp$ because $z_*\in\Fp$ and the rational functions have coefficients in $\Fp$. The value is zero if $M_c$ is regular. Then $M_c-\lambda L_1$ is regular, because $M_c/L_1-\lambda$ vanishes at the simple pole of $L_1$. The pole of $L_1(z^p)$ has order $p$ and the remaining terms in \eqref{eq:cubic} are regular. It follows that
\[
 P-3T/4+\lambda T=0
\]
identically, since a nonzero polynomial of degree at most $p-1$ cannot have order $p$ at $z_*$. Divide by $A^2$, reflect, and add the two identities. The term containing $\lambda$ cancels. Since $p$ is odd we have proved that continuation forces
\[
 P-\tfrac34 T=0 .
 \tag{19}\label{eq:invariant}
\]

\subsection{Removing the common Morita factor}\label{sec:log}

To compute the first few coefficients testing \eqref{eq:invariant}, introduce
\[
 R_j=\frac{\binom{2j}{j}}{2^j},\qquad
 f_j(y)=\prod_{i=1}^j\frac{1+y/(i-1/2)}{1+y/i},\qquad
 \mathcal V(y,Z)=\sum_{j=0}^h R_j^n f_j(y)^n Z^j .
\]
Here $Z=2^{-n}z$ and $R_j=2^j w_j$. The shift formula of Section~\ref{sec:det} shows that $U_z1=L(px)^n\mathcal V(px,Z)$. This equality is exact for the nonnegative digits. Hence, modulo $p^4$ in the generic algebra,
\[
 \Psi(z,x)\equiv n\log L(px)
       +\log\frac{\mathcal V(px,Z)}{\mathcal V(0,Z)} .
\]
For $i=1,2,3$ put $\ell_i(Z)=[y^i]\log\mathcal V(y,Z)$, using the expansion at $Z=0$. These coefficients are integral, since $\mathcal V(0,Z)$ has constant term $1$ and the only integer denominators needed for degrees $1,2,3$ in $y$ are units. The nonnegative-digit expression involves only rational functions whose denominators are units at $Z=0$, so its reduced coefficients can be expanded there.

The unshifted logarithm is odd and its cubic coefficient is divisible by $p^3$. Comparing coefficients of $x^2$ and $x^3$ gives
\[
 \bar\ell_2=0,\qquad
 P/A^2=\overline{\ell_2/p},\qquad
 T/A^2=\bar\ell_3+\kappa
\]
for a constant $\kappa\in\Fp$. In particular, the coefficient of $Z$ in $T/A^2$ is the cubic coefficient in $y$ of
\[
 f_1(y)^n=\left(1+\frac{y}{1+y}\right)^n
 =1+ny+\bigg(\binom n2-n\bigg)y^2+
 \bigg(n-2\binom n2+\binom n3\bigg)y^3+O(y^4).
\]
Here $R_1=1$ and $n\equiv3\bmod p$, so the cubic coefficient reduces to $3-6+1=-2$. This proves $T\ne0$, as required for \eqref{eq:cubic}--\eqref{eq:invariant}.

Because $\mathcal V(y,0)=1$, both $\ell_2(0)$ and $\ell_3(0)$ vanish. Equation \eqref{eq:invariant} first forces $\kappa=0$ by evaluation at $Z=0$, and then gives
\[
 \ell_2/p\equiv\tfrac34\ell_3\pmod p .
 \tag{20}\label{eq:contradiction}
\]
Writing $m=(n-3)/p$, the comparison of the coefficients of $Z$ gives
\[
 \frac{n(n-3)}{2p}=\frac{nm}{2}\equiv-\frac32\pmod p,
 \qquad m\equiv-1\pmod p.
\]
Hence $n\equiv3-p\bmod p^2$.

\subsection{The coefficient of \texorpdfstring{$Z^2$}{Z squared} for \texorpdfstring{$p\ge11$}{p at least 11}}

Since $R_2=3/2$, the quadratic coefficient of the logarithm in $Z$ is
\[
 [Z^2]\log\mathcal V
 =R_2^n f_2(y)^n-\tfrac12 f_1(y)^{2n},\qquad
 f_2(y)=f_1(y)\frac{1+2y/3}{1+y/2}.
\]
For reproducibility write $u,v,w$ for the first three derivatives of $\log f_j$ at zero. They are
\[
 (u,v,w)=
 \begin{cases}
 (1,-3,14),&j=1,\\
 (7/6,-115/36,1549/108),&j=2 .
 \end{cases}
\]
For example the second factor of $f_2$ adds $2/3-1/2$ to $u$, $1/4-4/9$ to $v$, and $2(8/27-1/8)$ to $w$. Expansion of $\exp(k\log f_j)$ and differentiation in $k$ give
\[
 \begin{aligned}
 [y^2]f_j^k&=(kv+k^2u^2)/2,\\
 [y^3]f_j^k&=(kw+3k^2uv+k^3u^3)/6,\\
 [y^2](-f_j^k\log f_j)&=-v/2-ku^2.
 \end{aligned}
\]
Substitution yields
\[
\begin{array}{c|rrr}
 & [y^2]f_j^k & [y^3]f_j^k & [y^2](-f_j^k\log f_j)\\ \hline
 (j,k)=(1,6)&9&-4&-9/2\\
 (j,k)=(2,3)&4/3&-265/108&-179/72
\end{array}
\]
Thus $\bar\ell_2=0$ implies $(4/3)R_2^n-9/2=0$ in $\Fp$, or $R_2^{n-3}=1$. In particular $(R_2^m)^p=1$ modulo $p$, whence $R_2^m\equiv1\bmod p$. Raising $1+p\Zp$ to the $p$th power lands in $1+p^2\Zp$ by the binomial theorem. It follows that $R_2^n\equiv R_2^3=27/8\bmod p^2$.

For degree two in $y$ we must retain one more digit. The exponent $n$ changes from $3$ by $-p$ modulo $p^2$, while $2n$ changes from $6$ by $-2p$. The expressions in the first column are polynomials in $k$ of degree two, so their first Taylor corrections suffice. The terms of order zero cancel since $(27/8)(4/3)=9/2$. We obtain
\[
 \begin{aligned}
 [Z^2](\ell_2/p)&\equiv
   \frac{27}{8}\left(-\frac{179}{72}\right)-\frac12\cdot2\left(-\frac92\right)
   =-\frac{249}{64},\\
 [Z^2]\ell_3&\equiv
   \frac{27}{8}\left(-\frac{265}{108}\right)-\frac12(-4)
   =-\frac{201}{32}\pmod p .
 \end{aligned}
\]
The difference required to vanish by \eqref{eq:contradiction} is
\[
 -\frac{249}{64}+\frac34\frac{201}{32}=\frac{105}{128}.
\]
Since $105=3\cdot5\cdot7$, this contradicts \eqref{eq:contradiction} for every $p\ge11$.

\subsection{The primes five and seven}

For $p=5,7$, retain $n\equiv3\bmod p$ and let $r$ denote the class of $n$ modulo $p-1$. In the residue field $w_j^n=w_j^r$ because $w_j$ is a unit for $j\le h$. Set
\[
 u_j=\sum_{i=1}^j\left(\frac1{i-1/2}-\frac1i\right),\quad
 b_j=[y]f_j^3=3u_j,\quad
 c_j=[y^2]f_j^3=\frac{3K_j+9u_j^2}{2}.
\]
Write $B_0=\sum_{j=0}^h w_j^r b_j z^j$ and $C_0=\sum_{j=0}^h w_j^r c_j z^j$. Restoring the common Morita factor changes $(B_0,C_0)$ to
\[
 (B_0+\rho A,\ C_0+\rho B_0+\rho^2 A/2)
\]
for a constant $\rho$. The mixed and square terms cancel in $AC-B^2/2$. Likewise $B\mapsto B+\rho A$ preserves $\Delta$ and $\Delta M$ because the added summands cancel in $A\theta^j B-B\theta^j A$. It changes $B/A$ by a constant. We can therefore compute these obstructions with $B_0,C_0$.

The following short lists are indexed from $0$ to $h$.
\[
\begin{array}{c|ccc}
 p &(w_j)&(b_j)&(c_j)\\\hline
 5&(1,3,1)&(0,3,1)&(0,0,3)\\
 7&(1,4,3,6)&(0,3,0,3)&(0,0,6,1)
\end{array}
\]
For each $0\le k\le2h$ the coefficient to test is
\[
 [z^k]N=\sum_{\substack{i+j=k\\0\le i,j\le h}}
 (w_iw_j)^r(c_j-b_i b_j/2).
\]
For $p=5$ this gives $[z^2]N=3-(9/2)3^{2r}$, zero exactly for odd $r$. For $p=7$ the same coefficient is $6\cdot3^r-(9/2)4^{2r}$, which takes the values $5,2,1,0,1,5$ for $r=0,\ldots,5$. All coefficients in the surviving cases are zero. To see this last step directly, the three pairs $(A,B_0)$ in the order $(p,r)=(5,1),(5,3),(7,3)$ are
\[
 \begin{aligned}
 &\big((z-1)^2,\ z(z-1)\big),\\
 &\big((z+1)^2,\ z(z+1)\big),\\
 &\big(-(z-1)(z+1)^2,\ -3z(z-1)(z+1)\big).
 \end{aligned}
\]
In the first two rows $C_0=3z^2$. In the last row $C_0=z^2(1-z)$, since $6\cdot3^3\equiv1$ and $6^3\equiv-1\bmod7$. Each gives $AC_0=B_0^2/2$.

For these pairs the calculation of the poles uses
\[
 \Delta M_c=A(3\theta^2 A+\theta^3 B_0)-B_0\theta^3 A
               +\tfrac34\theta\Delta+\tfrac3{16}\Delta .
\]
Differentiating each monomial by $\theta^i z^j=j^iz^j$ gives
\[
\begin{array}{c|c|l}
(p,r)&\Delta&\Delta M_c\\\hline
(5,1)&(z-1)^2(z+1)^2&-2(z-1)^4\\
(5,3)&(z-1)^2(z+1)^2&-2(z+1)^4\\
(7,3)&(z-1)^4(z+1)^2&-9(z-2)(z-1)^2(z+1)^2(z+3).
\end{array}
\]
If $\nu$ denotes order at $z=1$, the orders are as follows.
\begin{center}
\begin{tabular}{cccccc}\toprule
$p$ & $r$ & $\nu A$ & $\nu B_0$ & $\nu\Delta$ & $\nu(\Delta M_c)$\\\midrule
5&1&2&1&2&4\\
5&3&0&0&2&0\\
7&3&1&1&4&2\\\bottomrule
\end{tabular}
\end{center}
At $z=1$ the first row gives a pole of $B/A$ and the other two give a double pole of $M_c$. The only possible further root of $\Delta$ is $-1$. There the first row gives a double pole of $M_c$, and the last two give a double zero of $A$ and a simple zero of $B_0$. The latter makes $B/A$ singular. Thus Lemma~\ref{lem:hasse-formulas} and the pole comparison in \eqref{eq:cubic} exclude every remaining root. This finishes Proposition~\ref{prop:cube}.

Propositions~\ref{prop:nec} and \ref{prop:cube} prove Theorem~\ref{th:dom} for $n\ge4$. At $t=\pm a$, the parameter $z$ equals $1$, so the two determinants in \eqref{eq:hw-polys} have the same values $\varepsilon A(1)$ and $\Delta(1)$ at both points.

\section{Dimensions one, two and three}\label{sec:small}

\subsection{A rational expression in dimension one}

By \cite[\S8]{BV}, $t(q)=(q+q^{-1})^{-1}$ in dimension one. Define $C_0(X)=2$, $C_1(X)=X$ and $C_{k+1}(X)=XC_k(X)-C_{k-1}(X)$. Multiplication by $q+q^{-1}$ sends $q^k+q^{-k}$ to the sum of the analogous expressions with indices $k+1$ and $k-1$. Thus $C_k(q+q^{-1})=q^k+q^{-k}$ and
\[
 s(t)=\frac{1}{C_p(1/t)}=\frac{t^p}{t^pC_p(1/t)}.
\]
The substitution $X\mapsto q+q^{-1}$ is injective on $\Fp[X]$ by comparison of the highest Laurent powers. The Frobenius identity in $\Fp[q,q^{-1}]$ therefore implies $C_p(X)\equiv X^p\bmod p$. Since $C_p$ is monic of degree $p$, the denominator $t^pC_p(1/t)$ is an integral polynomial congruent to $1$ modulo $p$. This proves existence on every integral disc. Setting $q=\pm1$ gives $C_p(\pm2)=\pm2$, so the points $\pm1/2$ are fixed. This argument is independent of the inversion law of Theorem~\ref{th:inv}, which assumes $n\ge2$.

\begin{proposition}\label{prop:small}
For $n=2,3$ and every odd prime $p$, the criterion on a unit disc centred at $t_*$ is
\[
 s\in R_{t_*}\quad\Longleftrightarrow\quad H_1(t_*)\ne0.
\]
At the centres $\pm a$ continuation exists for all odd primes in dimension two and exactly for $p\equiv1\bmod4$ in dimension three. The corresponding points are fixed whenever continuation exists.
\end{proposition}

The sufficiency requires care at a zero of $H_2$. Both small dimensions are controlled by the same Legendre parameter. We first compute the two determinants, then explain why passing to a quotient by the involution of the Legendre line introduces no new restriction at a branch point.

\subsection{The Legendre parameter and its periods}

Let $\lambda$ be the classical modular lambda function in the nome convention $\lambda(w)=16w+O(w^2)$. With $w=q^2$ write
\[
 X=\lambda(w),\qquad Y(X)=\lambda(w^p).
\]
As $16$ is a unit, the inverse of $w\mapsto X$ exists formally over $\Zp$. The series $Y$ reduces to $X^p$. The modular parametrizations of \cite[\S8]{BV} give
\[
 \begin{array}{c|cc}
   &16t(q)^2 &16s(t(q))^2\\ \hline
 n=2& X &Y(X)\\
 n=3& X(1-X)&Y(X)(1-Y(X)).
 \end{array}
\]
The second column of values results from replacing $q$ by $q^p$ in the first. To verify the factor $16$ in dimension three, use the theta products
\[
 \begin{aligned}
 X&=16w\prod_{j\ge1}\frac{(1+w^{2j})^8}{(1+w^{2j-1})^8},\\
 1-X&=\prod_{j\ge1}\frac{(1-w^{2j-1})^8}{(1+w^{2j-1})^8}.
 \end{aligned}
\]
The identity $\prod_{j\ge1}(1-w^{2j-1})=\prod_{j\ge1}(1+w^j)^{-1}$ follows by dividing the product over all positive indices by the product over the even indices. Substitution gives
\[
 X(1-X)=16w\prod_{j\ge1}\frac{(1+w^{2j})^{24}}{(1+w^j)^{24}},
\]
which is $16t(q)^2$ for the dimension-three product in \cite[\S8]{BV} with $t(q)=q+O(q^3)$.

Let $F_n$ denote the period in dimension $n$. The constant term of $g^{2j}$ is $\binom{2j}{j}^n$, while the odd powers have zero constant term. Hence
\[
 F_n(t)=\sum_{j\ge0}w_j^n(4^nt^2)^j,\qquad
 \mathcal F(X)=\sum_{j\ge0}w_j^2 X^j={}_2F_1(1/2,1/2;1;X).
\]
Here $w_j$ with a subscript denotes a binomial weight. The cusp identities for the two dimensions are
\[
 \begin{aligned}
 F_2(t)&=\mathcal F(X) &&(16t^2=X),\\
 F_3(t)&={}_3F_2(1/2,1/2,1/2;1,1;4X(1-X))\\
       &={}_2F_1(1/4,1/4;1;4X(1-X))^2
         =\mathcal F(X)^2 &&(16t^2=X(1-X)).
 \end{aligned}
\]
The last two equalities are Clausen's identity and the quadratic transformation on the branch $X=0$ at the cusp, as in \cite[\S8]{BV}.

\subsection{Determining both Hasse--Witt factors}

Put $D(X)=\sum_{j=0}^h\binom hj^2X^j$ with $h=(p-1)/2$. In dimension two,
\[
 H_1=\sum_{j=0}^h\binom{p-1}{2j}\binom{2j}{j}^2 t^{2j}
     = D(16t^2)\quad\text{in }\Fp[t].
\]
In fact $\binom{p-1}{2j}\equiv1$ and $w_j=(-1)^j\binom{-1/2}{j}\equiv(-1)^j\binom hj\bmod p$ for $j\le h$. In dimension three use $H_1\equiv F_n^{1-p}$, established by constant term extraction in Lemma~\ref{lem:hasse-formulas}. Its proof of that congruence only uses the form of $f_t$ and holds also in these dimensions. The period identity yields $H_1=D(X)^2$ for $16t^2=X(1-X)$.

For the second determinant we compute $W=F_n^2t\,d\log q/dt$. The Gauss equation is
\[
 X(1-X)\mathcal F''+(1-2X)\mathcal F'-\tfrac14\mathcal F=0 .
\]
At the cusp, a logarithmic solution is $\mathcal G=\mathcal F\log w$ up to a constant multiple of $\mathcal F$, by the Schwarz map in dimension two. The Wronskian $\mathcal W=\mathcal F\mathcal G'-\mathcal F'\mathcal G$ satisfies
\[
 \mathcal W'=-\frac{1-2X}{X(1-X)}\mathcal W,\qquad
 \mathcal W\sim\frac1X\quad(X\to0),
\]
the latter because $w=X/16+O(X^2)$. Thus $X(1-X)\mathcal W=1$, and
\[
 \frac{d\log w}{dX}=\frac{\mathcal W}{\mathcal F^2}
             =\frac{1}{X(1-X)\mathcal F(X)^2}.
\]
The identity relates only $w$ and $X$ and can therefore be used in both dimensions. In dimension two, $t\,dX/dt=2X$, so
\[
 W=\frac{\mathcal F^2}2\frac{2X}{X(1-X)\mathcal F^2}
   =\frac1{1-X}.
\]
In dimension three, $(1-2X)t\,dX/dt=2X(1-X)$ and $F_3=\mathcal F^2$. The same differentiation gives
\[
 W=\frac{\mathcal F^4}{2}\frac{2X(1-X)}{(1-2X)X(1-X)\mathcal F^2}
   =\frac{F_3}{1-2X}.
\]
Taking $W^{1-p}$ modulo $p$ by \cite[Proposition~7.9]{BV}, and using $(1-2X)^2=1-64t^2$ in dimension three, we obtain
\[
 \begin{array}{c|cc}
   &H_1&H_2\\\hline
 n=2&D(16t^2)&(1-16t^2)^{p-1}\\
 n=3&D(X)^2\quad(16t^2=X(1-X))&
              H_1(1-64t^2)^h.
 \end{array}
\]

\subsection{Removing the extra denominator on the Legendre line}

We give the ring argument leading to the ordinary Legendre domain, also discussed in \cite[\S8]{BV} in connection with Deligne's theorem. A hat on a ring denotes $p$-adic completion. Write $\widetilde D\in\Zp[X]$ for the binomial lift of $D$. Two polynomials having the same reduction can be interchanged as inverted denominators after completion. Indeed, after one is inverted, the quotient of the other by it has the form $1+p u$ and has inverse $\sum_{j\ge0}(-pu)^j$.

First consider $n=2$. The two-factor domain of \cite[Theorem~7.15]{BV} and the determinant table put $s^2$ in
\[
 \widehat{\Zp[t,1/(\widetilde D(16t^2)(1-16t^2))]}.
\]
This ring is free with basis $1,t$ over $\widehat{\Zp[X,1/(\widetilde D(X)(1-X))]}$, where $X=16t^2$. This follows before completion by splitting powers into even and odd ones, and finite direct sums commute with completion. The cusp identity $16s^2=Y(16t^2)$ makes this element invariant under $t\mapsto-t$ by injectivity of the cusp expansion. Since $2$ is a unit,
\[
 Y(X)\in\widehat{\Zp[X,1/(\widetilde D(X)(1-X))]} .
\]

Let $G_p(X,Y)$ be the modular equation of Dwork \cite[\S7, (7.9)--(7.10)]{Dwork}. It is monic in $Y$ of degree $p+1$ and satisfies
\[
 G_p(X,Y)=G_p(1-X,1-Y),\qquad
 G_p(X,Y)\equiv(X^p-Y)(X-Y^p)\pmod p.
\]
The root $Y=X^p$ modulo $p$ is simple over $\Fp(X)$ since the derivative in $Y$ there is $X^{p^2}-X\ne0$. Therefore $Y(X)$ and $1-Y(1-X)$ coincide by uniqueness of the Hensel lift in the generic completed ring in $X$.

We spell out how the other denominator behaves under reflection. Expansion of the binomials gives
\[
 [x^{2h}]\big(x(x-1)(x-X)\big)^h=(-1)^hD(X).
\]
Modulo $p$, translation of a polynomial of degree at most $3h$ cannot transfer any higher power into degree $2h=p-1$. Indeed $p\le k\le3h<2p-1$ implies $\binom{k}{p-1}\equiv0\bmod p$, by the factor $p$ in the numerator and its absence in both denominator factorials. Reflection $x\mapsto1-x$ preserves the coefficient in degree $2h$ since $2h$ is even. The cubic becomes $-x(x-1)(x-(1-X))$, proving
\[
 D(1-X)=(-1)^hD(X)\qquad\text{in }\Fp[X].
\]
Thus the reflected expression for $Y$ belongs to $\widehat{\Zp[X,1/(\widetilde D(X)X)]}$ as well.

For each $j\ge1$ set $B_j=(\Zp/p^j)[X,1/\widetilde D(X)]$. The two expressions modulo $p^j$ agree in the common localization $B_j[1/(X(1-X))]$, since this ring injects into the generic localization modulo $p^j$ by reduction modulo $p$ and induction on $j$. Write the common element as $y_j$. For some $u,v\ge0$ both $X^u y_j$ and $(1-X)^v y_j$ lie in $B_j$. The ideals generated by $X^u$ and $(1-X)^v$ are comaximal, as is seen by expanding $(X+(1-X))^{u+v}$. Hence $y_j\in B_j$. The $y_j$ are compatible by the same injectivity, proving
\[
 Y(X)\in\widehat{\Zp[X,1/\widetilde D(X)]}.
\]
This includes $X=1$ when $D(1)\ne0$.

\subsection{Descent through the branch point}

For $n=3$ set $r=X(1-X)$. Since $D(X)^2$ is invariant under $X\mapsto1-X$, it is a polynomial in $r$ over $\Fp$. Indeed, $X^2=X-r$ and $2$ is invertible, so $\Fp[X]$ has basis $1,1-2X$ over $\Fp[r]$. Reflection fixes the first basis element and negates the second. Pick a lift $D^\flat(r)$ of the invariant polynomial. The completed ring obtained by inverting $D^\flat(X(1-X))$ agrees with that obtained by inverting $\widetilde D(X)$, since their reductions are $D(X)^2$ and $D(X)$. The same basis gives the integral splitting
\[
 \widehat{\Zp[X,1/\widetilde D(X)]}
   =B\oplus (1-2X)B,\qquad
 B=\widehat{\Zp[r,1/D^\flat(r)]}.
\]
The reflection formula for $Y$ places the invariant $Y(X)(1-Y(X))$ in $B$. At no point has the element $1-2X$ been inverted. Thus this argument remains valid at $X=1/2$.

In both dimensions substitute $16t^2$ for the base parameter ($X$ or $r$). On a unit disc with $H_1(t_*)\ne0$ the resulting formula gives $s^2\in R_{t_*}$. Its reduction is $t^{2p}$. To see the Hensel lift explicitly, let $V_*$ denote this element of $R_{t_*}$ and take $s_1=t^p$. If $s_j^2\equiv V_*\bmod p^j$, the next approximation $s_{j+1}=s_j+p^j d$ must satisfy
\[
 2s_jd\equiv(V_*-s_j^2)/p^j\pmod p .
\]
The right side is integral by construction. Since $2s_j\equiv2t^p$ is a unit on a unit disc, $d$ exists and is unique modulo $p$. The approximations converge in $R_{t_*}$. In the generic ring the root with this reduction is unique, so the limit agrees with $s$.

The two distinguished classes in dimension two have $X=1$, where Vandermonde's identity gives
\[
 D(1)=\sum_{j=0}^h\binom hj\binom h{h-j}
     =\binom{2h}h\ne0\pmod p .
\]
In dimension three these classes have $r=1/4$ and $X=1/2$. Substitute $x=(u+1)/2$ in the preceding coefficient formula. Translation does not mix higher terms into degree $2h$, as proved above, and scaling contributes $2^{-2h}$. We get
\[
 2^{-2h}(-1)^hD(1/2)
 =8^{-h}[u^{2h}](u^3-u)^h
 =8^{-h}
 \begin{cases}
 0,&h\ \text{odd},\\
 (-1)^{h/2}\binom{h}{h/2},&h\ \text{even}.
 \end{cases}
\]
Indeed $(u^3-u)^h=u^h(u^2-1)^h$, so the required degree is possible exactly when $h$ is even. The displayed binomial is then a unit. This proves the claimed congruence condition on $p$ for $H_1$.

\subsection{The elliptic obstruction}

For $n=2,3$ a continuation on a unit disc forces $ts'/(ps)$ to be regular there. Indeed $s\equiv t^p$ implies $s'\equiv0\bmod p$ in the local ring. The logarithmic differentiation in Lemma~\ref{lem:hasse-formulas} identifies its reduction with $H_2/H_1^2$ for both dimensions. Away from $t\equiv\pm a$, the determinant table gives, respectively,
\[
 \frac{(1-16t^2)^{p-1}}{H_1^2},\qquad
 \frac{(1-64t^2)^h}{H_1}.
\]
At a zero of $H_1$ in those discs the respective numerator is a unit, a contradiction.

It remains to exclude the dimension-three discs of $\pm a$ when $p\equiv3\bmod4$. Suppose $s$ extends to such a disc. By Theorem~\ref{th:inv} its value at the centre must be $\pm a$ with the same sign. We need an algebraic relation that can be evaluated there even when $D(1/2)=0$. Let
\[
 \mathcal P(X,Z)=\prod_{G_p(X,Y_i)=0}\big(Z-Y_i(1-Y_i)\big),
\]
where the roots are counted with multiplicity. Monicity and symmetry in the roots give a polynomial in $X,Z$ with $p$-integral rational coefficients. Replacing $X$ by $1-X$ replaces the roots by $1-Y_i$, so $\mathcal P(X,Z)=\mathcal P_0(X(1-X),Z)$ for a polynomial $\mathcal P_0$. The formal identity at the cusp yields the generic identity
\[
 \mathcal P_0(16t^2,16s(t)^2)=0.
\]
Under the continuation hypothesis it holds in $R_{t_*}$ by injectivity. Evaluating at the corresponding fixed point would give $\mathcal P_0(1/4,1/4)=0$. In characteristic zero, $X(1-X)=1/4$ forces $X=1/2$, and $Y_i(1-Y_i)=1/4$ forces $Y_i=1/2$. Since the coefficients of the modular equation are rational, we may read $G_p(1/2,1/2)=0$ over $\mathbb C$.

The conjugates in the level-two modular equation correspond to the $p+1$ cyclic quotients of degree $p$ \cite[\S7(b)]{Dwork}. Concretely, the lattices for $p\tau$ and $(\tau+2j)/p$ with $0\le j<p$ represent the index-$p$ possibilities, since multiplication by $2$ permutes the residues. The parameter $1/2$ is neither $0$ nor $1$, so a root equal to $1/2$ would give a cyclic self-isogeny of the corresponding elliptic curve. The change $x=(u+1)/2$ identifies that curve over $\mathbb C$ with $v^2=u^3-u$, whose automorphism $(u,v)\mapsto(-u,iv)$ has order four. Its lattice is stable under multiplication by $i$ and is homothetic to $\mathbb Z[i]$ because the Gaussian integers form a principal ideal domain. The curve has $j=1728$ and endomorphism ring $\mathbb Z[i]$. For $a_1+i a_2$ the index of the image lattice is
\[
 \det\begin{pmatrix}a_1&-a_2\\a_2&a_1\end{pmatrix}=a_1^2+a_2^2 .
\]
This is the degree of the endomorphism and cannot equal $p\equiv3\bmod4$, since a square is $0$ or $1$ modulo $4$. The argument includes $p=3$.

This proves Proposition~\ref{prop:small}. Together with dimension one and Propositions~\ref{prop:nec} and \ref{prop:cube}, it finishes the proof of Theorem~\ref{th:dom}. Corollary~\ref{cor:disc} follows from Theorem~\ref{th:inv} for $n\ge2$ and the explicit values of $C_p$ for $n=1$.

\section{Examples and the scope of the classification}\label{sec:examples}

At $z=1$ each polynomial in \eqref{eq:polynomials} and its Euler derivative can be evaluated with $h+1$ terms. The following four cases distinguish the possible mechanisms. Residues are represented by integers between $0$ and $p-1$.
\begin{center}
\begin{tabular}{ccccl}\toprule
$n$&$p$&$H_1(a)$&$H_2(a)$&Conclusion for $s$ at $a$\\\midrule
4&5&3&3&Continuation and a fixed point\\
5&7&0&4&First derivative obstruction\\
6&11&3&0&Quadratic obstruction\\
23&5&4&0&Cubic obstruction\\\bottomrule
\end{tabular}
\end{center}

\begin{example}[An ordinary disc]
For $p=5$ one has $h=2$, $(w_0,w_1,w_2)=(1,3,1)$ and $(D_0,D_1,D_2)=(D_0,D_0+1,D_0+2)$ in $\mathbb F_5$. For $n=4$ we may remove the constant multiple $nD_0 A$ from $B$ in \eqref{eq:polynomials}. With $A=1+z+z^2$ and $B_0=4(z+2z^2)$ we find
\[
 A(1)=3,\qquad \theta A(1)=3,\qquad B_0(1)=2,\qquad \theta B_0(1)=0.
\]
Consequently $\Delta(1)=9+3\cdot0-2\cdot3=3$. Since $\varepsilon=1$, both determinants equal $3$.
\end{example}

\begin{example}[An obstruction at the first derivative]
For $n=5$ and $p=7$ we have $\bar a=2$. Using the unmodified $B$ gives
\[
 A=1+2z+5z^2+6z^3,\quad B=1+5z+5z^2+z^3,\quad
 \Delta=(1+z^3)^2.
\]
Here $A(1)=0$, $A'(1)=2$ and $B(1)=5$, so the principal part of $\overline{\alpha/7}=B/A$ is $(5/2)/(z-1)=6/(z-1)$ in characteristic seven. This contradicts the regularity obtained by dividing $\alpha$ by $7$ in $R_a$.
\end{example}

\begin{example}[A quadratic obstruction of order nine]
For $n=6$, $p=11$ and $u=z-1$, the coefficients of $A$ are $1,5,1,1,5,1$ modulo $11$. Substitution of $z=1+u$ in \eqref{eq:polynomials} and \eqref{eq:num} gives
\[
 A=3+O(u),\qquad \Delta=10u^2+O(u^3),\qquad N=4u^2+O(u^3).
\]
For instance the coefficient of $u^2$ in any polynomial $\sum d_jz^j$ is $\sum_j\binom j2d_j$. Thus $(\theta\Delta/\Delta)(z^{11})$ has pole order $11$ and $N/A$ has zero order two. Equation \eqref{eq:quadratic} gives a pole of order $11-2=9$ in $k_1$.
\end{example}

\begin{example}[A cubic obstruction of order nine]
For $n=23$ and $p=5$ we have $n\equiv3$ modulo both $5$ and $4$. In the second row of the small-prime calculation, $A=(z+1)^2$ and $B_0=z(z+1)$. The quadratic numerator vanishes identically. The cubic numerator from Section~\ref{sec:cubica} reduces to
\[
 T=2(z-1)(z+1)(z^2+z+1).
\]
At $z=1$ it has a simple zero, whereas $M_c$ has a double pole. The product $T M_c(z^5)$ therefore has pole order $10-1=9$. In \eqref{eq:cubic} the term involving $L_1(z^5)$ has pole order at most five and $A(1)=4$, so $k_1$ has pole order nine.
\end{example}

The classification asks for compatible rational approximations to the generic lift with denominators invertible throughout the given residue disc. On an admitted disc this provides an evaluation at every point. On an excluded disc the obstruction concerns that specific form of continuation. It does not preclude an isolated root of an algebraic correspondence or an extension defined by a different analytic condition.

\section{Geometric residue discs and periodic points}\label{sec:geometric}

\subsection{The local extension test}
Let $K/\mathbb Q_p$ be finite, with integers $\mathcal O$, maximal
ideal $\mathfrak m$ and residue field $k$. For $\xi\in k$ choose
any lift $b$ in the maximal unramified subfield $K_0$. The local
ring for this disc is
\[
 R_{\xi,K}=\widehat{\mathcal O[t]_{(\mathfrak m,t-b)}}.
\]
Completion at $\mathfrak m$ and completion at $p$ agree since their
powers are cofinal. The generic ring is defined by localizing at
$\mathfrak m\mathcal O[t]$ before completion.

It suffices to test membership over $K_0$. Indeed, with
$\mathcal O_0$ its ring of integers, $\mathcal O$ is free over
$\mathcal O_0$ with basis $1,\pi,\ldots,\pi^{e-1}$ for a uniformizer
$\pi$ of the totally ramified extension of degree $e$. The tensor
product of the unramified local ring before completion with
$\mathcal O$ is already local. It is integral over the base, and its
quotient by the extended maximal ideal is $k[\pi]/(\pi^e)$, which has
one maximal ideal. The same assertion holds at the generic prime
with $k(t)$ in place of $k$. Localization and then completion
therefore give the displayed free basis in both rings. The generic
element $s$ has only its first coordinate nonzero. Membership before
and after scalar extension is equivalent, by comparison of that
coordinate.

Over $K_0$, reduction of the local ring injects into $k(t)$.
Consequently the saturation argument of Section~\ref{sec:intro}
works verbatim with uniformizer $p$. The sufficiency proofs for
all dimensions apply over $k$, and the zero disc is admitted by
the nonvanishing of both determinants at zero. In dimensions two
and three the first-derivative test applies at every root of $H_1$
except at the indicated branch points, which are rational over
$\Fp$ and were treated in Section~\ref{sec:small}.

For $n\ge4$ and $p\ge5$, let $z_*=(\bar a/\xi)^2$ at a nonzero
residue. The parameter $z-z_*$ is a uniformizer at $\xi$ over $k$.
Every rational function $D$ in the obstruction argument has
coefficients in $\Fp$, so
\[
 D(z^p)=D(z)^p,\qquad
 \ord_{z_*}D(z^p)=p\,\ord_{z_*}D(z).
\]
This replaces the identity $z^p-z_*=(z-z_*)^p$ used for rational
centres. In the cubic proof with $M_c/L_1$ regular, put
$\lambda=((M_c/L_1)(z_*))^p\in k$. Then
$M_c(z^p)-\lambda L_1(z^p)$ is regular because
$M_c(z)-(M_c/L_1)(z_*)L_1(z)$ is regular before taking its $p$th
power. The degree argument forces $P-3T/4+\lambda T=0$ in $k[z]$.
Reflection fixes $\lambda$ and the same addition gives
\eqref{eq:invariant}. All the coefficient contradictions are over
$\Fp$ and remain valid. The explicit factorizations for $5,7$
already list every geometric zero of the relevant $\Delta$.

\subsection{Additional roots in characteristic three}
In characteristic three set $y=(-1)^n z$. We have
$A=1+y$, $B=n(1-y)$ and $\Delta=A^2+ny$.
At $y=-1$ the quotient $B/A$ has a pole if $3\nmid n$.
If $3\mid n$, the scaled quotient of
Section~\ref{sec:necessary} has numerator $n_0(1-y)$, again nonzero
there, and $\Delta=A^2$ gives no further roots.
When $n\equiv2\bmod3$, one has $\Delta=(1-y)^2$.
The computation at \eqref{eq:ternary} applies with $y$ in place
of $z$ since $\theta=y\,d/dy$ and $y(z^3)=y^3$.
The same coefficient of $(1-y)^{-3}$ is nonzero.

When $n\equiv1\bmod3$, $\Delta=1+y^2$ has two further geometric
roots. The logarithmic calculation modulo $27$ that leads to
\eqref{eq:ternary} uses only $n\ge4$ and $3\nmid n$. With
$R_1=(1-y)/(1+y)$, it gives at this residue of $n$
\[
 k_1=-\frac A2
 \frac{(1-R_1^2)(-y^6)-R_1^3y^3}{1+y^6}.
\]
Indeed $\theta\Delta=-y^2$ and $\Delta-A^2=y$. At $y^2=-1$
one has $R_1=-y$, $R_1^2=-1$, $R_1^3=y$. The numerator in the
fraction is $2-1=1$, while the denominator is $(1+y^2)^3$.
This pole contradicts regularity of $k_1$. The table in
Theorem~\ref{th:dom} is now established at every geometric point.

\subsection{The dynamics on the admitted discs}
Write $D_\xi$ for the disc of $\xi$ in $\mathcal O$. Since $s$
reduces to $t^p$, it maps $D_\xi$ to $D_{\xi^p}$, also admitted
because the two determinant polynomials are defined over $\Fp$.
In the unramified local ring $s(t)=t^p+pV(t)$ for an integral
$V$ by saturation. For $x,y\in D_\xi$, every rational approximant to
$V$ with unit denominator has difference divisible by $x-y$.
Passing to the limit preserves this assertion. For $x\ne y$ the
quotient
\[
 \frac{x^p-y^p}{x-y}=\sum_{j=0}^{p-1}x^{p-1-j}y^j
\]
reduces to $p\xi^{p-1}=0$. Thus $s(x)-s(y)\in\mathfrak m(x-y)$
and each step is strictly contracting, with a uniform factor
$|\pi|_p$. Let $d=[\Fp(\xi):\Fp]$. The map $s^{\circ d}$ is a
contraction of the complete disc into itself. Iteration from a point
in $K_0$ constructs its unique fixed point $b_\xi$ in $K_0$.
Its period is exactly $d$ by reduction. A periodic point in the same
disc has period divisible by $d$, hence is fixed by an iterate of
this contraction and coincides with $b_\xi$. The zero disc gives
$b_0=0$ by the cusp expansion.

Both $s(b_\xi)$ and the arithmetic Frobenius conjugate of $b_\xi$
in $K_0$ are periodic points reducing to $\xi^p$ because the
rational approximations are compatible with coefficient conjugation.
For the latter assertion, applying the arithmetic Frobenius to a
local representative at $\xi$ gives the representative at $\xi^p$,
by generic injectivity. Therefore both points equal $b_{\xi^p}$.
Oddness and Theorem~\ref{th:inv} give
\[
 b_{-\xi}=-b_\xi,\qquad b_{\bar a^2/\xi}=a^2/b_\xi
                   \quad(n\ge2,\ \xi\ne0).
\]
This proves Theorem~\ref{th:periods}. In particular if $i^2=-1$
in an unramified extension and the disc of $ia$ is admitted,
negated inversion fixes $ia$ and $-ia$. Thus
$s(ia)=i^p a$, by reduction, and the period is one or two according
as $p\equiv1$ or $3\bmod4$. The corresponding argument of the period series is $4^n(ia)^2=-1$.

\begin{corollary}[Counting the cycles]\label{cor:plaincycles15}
Put $P=1,H_1,H_1H_2$ according as $n=1$, $n=2,3$ or $n\ge4$,
and set
\[
 N_j=p^j-\deg\gcd(P(t),t^{p^j}-t).
\]
Over all finite unramified extensions the number of cycles of
exact length $d$ in the admitted discs is
$\frac1d\sum_{j\mid d}\mu(d/j)N_j$, with $\mu$ the M\"obius
function.
\end{corollary}
\begin{proof}
The polynomial $t^{p^j}-t$ has distinct roots, exactly the elements
of $\mathbb F_{p^j}$. The common roots are precisely the excluded
classes. Thus $N_j$ counts points of period dividing $j$.
M\"obius inversion counts the points of exact period $d$, and each
cycle contains $d$ such points.
\end{proof}

\subsection{A finite calculation of the periodic parameters}
We explain how to compute the generic lift itself to a prescribed
precision, so that the iteration above can be implemented with
finite rational functions. For $n=1$ one uses the polynomial $C_p$
of Section~\ref{sec:small}. For $n\ge2$ keep the notation
$c,\alpha$ of \eqref{eq:discrepancy}. Their initial values modulo
$p$ are $c\equiv\varepsilon H_1t^{1-p}$ and $\alpha\equiv0$, by
the first Cartier moment. Suppose that $c_0,\alpha_0$ are known
modulo $p^j$, $j\ge1$, and take any integral rational lifts with
$\alpha_0\in pR$. At height $j$ define a two-entry column by
\[
 L(K)=\big(E_{p^j}(z^p,K),E_{3p^j}(z^p,K)\big)^{\rm tr}.
\]
With $Y=(E_{p^{j+1}}(z,1),E_{3p^{j+1}}(z,1))^{\rm tr}$ the
congruences of Section~\ref{sec:reflex} give
$Y\equiv cL(e^{\alpha x})\bmod p^{2j+2}$. Write $D=e^{\alpha_0x}$.
Then
\[
 Y-c_0L(D)
 =(c-c_0)L(D)+c_0(\alpha-\alpha_0)L(xD)+p^{2j}L(V)
       +O(p^{2j+2})
\]
for some integral $V\in\mathcal A$. The exponential remainder has
the stated precision since $ij-v_p(i!)\ge2j$ for $i\ge2$ and odd
$p$. Lemma~\ref{lem:det} shows that
$\det(L(D),L(xD))$ has valuation exactly $j$. Indeed $D-1$ and
$xD-x$ are in $p\mathcal A$, so replacing these columns by those
for $1,x$ changes the determinant by a multiple of $p^{j+1}$.
Cramer's rule now determines the two corrections modulo $p^{j+1}$.
The terms with $V$ have determinant valuation at least $3j$ before
division, and the final error has valuation at least $2j+2$.
Both leave precision at least $j+1$ after division by $p^j$.
All exponentials in this step may be truncated modulo $p^{2j+2}$.
The identity $s^2=a^2 z^{-p}e^{-\alpha}$ recovers $s$ by the
unique square root reducing to $t^p$ in the generic ring.

Before evaluation, reduce a generic approximation modulo $p$,
cancel common polynomial factors, and lift the reduced fraction
with a denominator that is a unit at $\xi$. Such a fraction exists
on an admitted disc by regularity over $k$. Subtract it and divide
by $p$. Saturation permits the same operation at every further
digit. Thus divisions in the generic system need never be performed
at a zero of its determinant. To compute $b_\xi\bmod p^N$, start
at any unramified lift of $\xi$ and iterate $s^{\circ d}$ at most
$\lceil(N-1)/d\rceil$ times at that precision. The initial error
has valuation at least one, and each return gains at least $d$.

\section{Two vertex coefficients determine the periodic parameters}
\label{sec:general46}

We now give an effective answer to \cite[Problem~46]{Vlasenko}
on the common ordinary locus of \cite[Theorem~44]{Vlasenko}.
The calculation works for all four families in that question. The
input at a given height consists of four finite sums, two at each
of two adjacent scales. Their determinant measures the distance to
the periodic lift, up to the precision available at that height.
In particular one need not construct the canonical coordinate or
evaluate a series based at the cusp on the unit circle.

\subsection{The vertex expansion}
Throughout this section take a completely symmetric family in the
sense of \cite[Definition~7.1 and Theorem~7.3]{BV}, in its support
lattice $\Gamma$. Write
\[
 g=g_0+\gamma\sum_{w\in\mathcal V}\mathbf x^w,\qquad
 f_b=1-bg,\qquad U_b=1/f_b,\qquad E_b=bg/f_b^2.
\]
Here $g_0,\gamma\in\mathbb Z$ as in \cite[Definition~43]{Vlasenko}.
The Newton polytope $\Delta$ is reflexive in this lattice,
$\Delta\cap\Gamma=\{0\}\cup\mathcal V$, and the finite group $G$
acts transitively on the vertices $\mathcal V$. Assume that $p$ is
odd and does not divide $\gamma\,|G|\,[\mathbb Z^n:\Gamma]$.
The functions $H_1,H_2$ in this section are the reductions of the
two normalized Hasse--Witt determinants of this family. The notation
$s$ now refers to its excellent lift. Our coefficient ring is the
ring of integers $\mathcal O$ of a finite unramified extension, with
arithmetic Frobenius $\varphi$. Bars denote reduction.

Fix a vertex $v$. Choose an integral functional $\ell$ with a
strict maximum at $v$. Such a choice follows by adding integral
outward normals to all facets through $v$. Since zero is interior,
$\ell(v)>0$. In the expansion towards decreasing $\ell$ we have
\begin{align}
 U_b&=-\frac{\mathbf x^{-v}}{b\gamma}
 \sum_{m\ge0}\left(\mathbf x^{-v}
 \left(z-\sum_{w\ne v}\mathbf x^w\right)\right)^m,
 &z&=\frac{b^{-1}-g_0}{\gamma} . \label{eq:vertex46}
\end{align}
Here $b$ is a unit. Every term inside the power has strictly negative
$\ell$-degree. The coefficient at $-(N+1)v$ therefore involves
only $0\le m\le N\ell(v)$. Define
\[
 P_N(b)=-b\gamma[\mathbf x^{-(N+1)v}]U_b
 =\sum_{m=0}^{N\ell(v)}
 [\mathbf x^{(m-N)v}]\left(z-\sum_{w\ne v}\mathbf x^w\right)^m.
\]
The finite sum is independent of the exposing functional, since
each contributing product satisfies the same bound for every such
functional. Transitivity gives independence of the choice of vertex.

For $j\ge0$ and $h\ge1$ put
\[
 V_j(b)=\binom{P_{p^j-1}(b)}{P_{2p^j-1}(b)},\quad
 c=\varphi b,\quad
 D_h(b)=\det\big(V_{h-1}(c),V_h(b)\big).
\]
The order of the columns fixes the sign of the correction. Let
$\xi=\bar b$, $\xi_i=\xi^{p^i}$ and define the following residue
field element, using the empty product at $h=1$:
\begin{equation}\label{eq:K46}
 K_h(\xi)=\xi\,\bar\gamma^2(-\bar\gamma\xi_h)^{-3}
 H_1(\xi)\prod_{i=1}^{h-1}H_2(\xi_i).
\end{equation}

\begin{proposition}[Distance and digit formula]\label{prop:digits46}
Assume $\xi H_1(\xi)H_2(\xi)\ne0$. Let $b_\xi$ be the unique
periodic point above $\xi$. Then for every $h\ge1$,
\begin{equation}\label{eq:distance46}
 \min\{v_p(D_h(b)),2h\}
 =\min\{h-1+v_p(b-b_\xi),2h\}.
\end{equation}
If $b\equiv b_\xi\bmod p^h$, the next digit is
\begin{equation}\label{eq:digit46}
 b_\xi\equiv b+p^h\varphi^{-1}\left(
 K_h(\xi)^{-1}\overline{D_h(b)/p^{2h-1}}\right)\pmod{p^{h+1}} .
\end{equation}
An arbitrary integral representative of the residue in parentheses
may be used. In particular $D_h(b)=0\bmod p^{2h}$ alone tests
$b=b_\xi\bmod p^{h+1}$. For $\xi\in\Fp^\times$ one has
$K_h=-H_1 H_2^{h-1}/(\xi^2\bar\gamma)$ at $\xi$ and $\varphi$
is the identity on $\Zp$.
\end{proposition}

\subsection{An elementary calculation with successive Cartier images}
Let $\mathscr C$ divide all exponents by $p$ and discard
nonintegral exponents. It acts on the variables only.
Use $W_m$ for the invariant Laurent polynomials supported in
$\Gamma\cap (m\Delta)^\circ$ and put
\[
 \mathcal L_a(b)=\left\{\sum_{i\ge0}p^i\frac{A_i}{f_b^{a+i}}
                  \ \middle|\ A_i\in W_{a+i}\right\}.
\]
Work modulo each power of $p$ first. The vertex expansion is faithful
on Laurent polynomials localized at $f_b$, since the geometric
inverse in \eqref{eq:vertex46} is a two-sided inverse and one can
clear the denominator. This observation also detects divisibility
coefficient by coefficient at every precision. Products of the
rational functions used below always have a well-defined expansion.

For $b'=\varphi b$, the polynomial
$J=(f_{b'}(\mathbf x^p)-f_b(\mathbf x)^p)/p$ is integral.
Put $m=a+i$, $l=\lceil m/p\rceil$. Expanding the inverse of
$(f_{b'}(\mathbf x^p)-pJ)^l$ gives
\begin{equation}\label{eq:propagate46}
 \mathscr C\left(\frac{p^i A_i}{f_b^m}\right)
 =\sum_{j\ge0}p^{i+j}\binom{l+j-1}{j}
 \frac{\mathscr C(A_i f_b^{pl-m}J^j)}{f_{b'}^{l+j}}.
\end{equation}
The extracted numerator is in $W_{l+j}$ by convexity and the
strict interior bound on $A_i$. Indeed before extraction its
support is inside $(p(l+j)\Delta)^\circ$. If $a\le p$ then
$l\le i+1$, and multiplying numerator and denominator by
$f_{b'}^{i+1-l}$ puts the summand into the slot of index $i+j$
of $\mathcal L_1(b')$. Moreover
\[
 \mathscr C\mathcal L_a(b)\subseteq\mathcal L_1(b')\quad(a\le p),
 \qquad A\in\mathcal L_a(b),\quad A\equiv0\bmod p
 \ \Longrightarrow\ A/p\in\mathcal L_{a+1}(b).
\]
For the last implication reduce the numerator $A_0$ modulo $p$.
It vanishes, and the first numerator after division is
$f_b(A_0/p)+A_1$. This argument requires no choice of a unique
representation. The inclusion $\mathcal L_a\subseteq\mathcal L_{a+1}$
also follows by multiplication by $f_b$.

Reflexivity means that the primitive integral facet inequalities
have right hand side one. Thus $W_1$ consists of constants and
$W_2$ is spanned by $1$ and the sum of all vertex monomials.
It follows that modulo $p$ the first space $\mathcal L_1(b)$
is generated by $U_b$ and the second $\mathcal L_2(b)$ has basis
$U_b,E_b$. In particular
\[
 \mathscr C U_b\equiv H_1(\bar b)U_{b'}\pmod p .
\]
To compute a second determinant, let $\pi$ take the two coefficients
at $-v,-2v$ in that order. Since $E_b=U_b^2-U_b$ we have
\begin{equation}\label{eq:pivot46}
 \det(\pi U_b,\pi E_b)=(-b\gamma)^{-3}.
\end{equation}
In fact the first two coefficients of $U_b^2$ are zero and
$(-b\gamma)^{-2}$, while the first coefficient of $U_b$ is
$(-b\gamma)^{-1}$.

For $A,B\in\mathcal L_2(b)$ write $[A,B]_b$ for the determinant
of their two residue columns in this basis. We claim
\begin{equation}\label{eq:wedge46}
 \overline{p^{-1}\det(\pi\mathscr CA,\pi\mathscr CB)}
 =(-\bar b'\bar\gamma)^{-3}H_2(\bar b)[A,B]_b .
\end{equation}
Both images reduce to multiples of $U_{b'}$, so the division is
integral. Changing $A$ by an element of $\mathcal L_2(b)$ divisible
by $p$ changes its image by $p$ times an element of
$\mathcal L_1(b')$ by the preceding inclusions with $a=3$.
The determinant therefore changes by a multiple of $p^2$.
The same argument applies to $B$. By bilinearity it suffices to
check $U_b,E_b$. For a numerator $A_0/f_b^2$ the first two terms
of \eqref{eq:propagate46} give modulo $p^2$
\[
 \frac{1}{f_{b'}^2}\mathscr C\left(A_0
 \big(2f_b^{p-2}f_{b'}(\mathbf x^p)-f_b^{2p-2}\big)\right).
\]
This is precisely the level-two matrix in \cite[Lemma~7.2]{BV}
before taking the determinant and dividing by $p$. The change from
$(1/f_b^2,bg/f_b^2)$ to $(U_b,E_b)$ has determinant one at both
ends. If $g_0\ne0$, extracting the constant coordinate entails
subtracting the constant part of the second basis vector, another
determinant-one operation. Explicitly, for a reduced numerator $J$
the second coordinate in the basis $(1,b'g)$ is
$w=[\mathbf x^v]J/(b'\gamma)$ and the first is
$\CT J-wb'g_0$. Replacing $b^p$ by $b'$ in the target
does not change the normalized determinant modulo $p$. Indeed the
change of the numerator is $-2(b'-b^p)g\mathscr C(A_0f_b^{p-2})$,
and modulo $p$ the latter extracted factor is the scalar multiplying
$U_{b^p}$ in the first reduction. Thus the changes in both columns
are proportional to their first reductions with the same vector
factor, so the determinant is unchanged modulo $p^2$ before division.
The change of the target basis is the identity modulo $p$.
Using \eqref{eq:pivot46} now proves \eqref{eq:wedge46}.

For clarity, iterate this calculation explicitly. Write $b_i=\varphi^i b$
and $A_i=\mathscr C^i U_b$. Its reduction is
$\prod_{\nu=0}^{i-1}H_1(\xi_\nu)$ times $U_{b_i}$, a nonzero vector.
Starting with $B_0=E_b$, choose $a_i\in\mathcal O$ so that
\[
 B_{i+1}=(\mathscr C B_i-a_i A_{i+1})/p\in\mathcal L_2(b_{i+1}).
\]
Such a scalar exists because the two columns reduce to the same
line and the first is nonzero. Division uses the inclusion for
$\mathcal L_1$. Equations \eqref{eq:pivot46} and \eqref{eq:wedge46}
show that $[A_{i+1},B_{i+1}]_{b_{i+1}}=H_2(\xi_i)[A_i,B_i]_{b_i}$.
Also $\mathscr C^i E_b=p^iB_i+d_iA_i$ for some $d_i\in\mathcal O$,
by induction from the displayed recursion. Hence
\begin{equation}\label{eq:iterated46}
 \overline{p^{-j}\det(\pi\mathscr C^jU_b,\pi\mathscr C^j E_b)}
 =(-\bar\gamma\xi_j)^{-3}\prod_{i=0}^{j-1}H_2(\xi_i).
\end{equation}
If $E_b$ is replaced by any $B_0\in\mathcal L_3(b)$, the first
image still belongs to $\mathcal L_1(b_1)$. The same subtraction
and division prove divisibility by $p^j$ in this case as well.
No determinant identity for $\mathcal L_3$ is needed.

\subsection{Proof of the distance formula}
The contraction proof in Section~\ref{sec:geometric} uses only
integral rational approximation, the reduction $s(t)\equiv t^p$
and stability of the open set under Frobenius. They hold here by
\cite[Theorem~7.3]{BV}. Thus $s(b_\xi)=\varphi b_\xi$ and
\[
 \delta=s(b)-c,\qquad v_p(\delta)=v_p(b-b_\xi)=e.
\]
Indeed $s(b)-s(b_\xi)$ gains at least one digit whereas
$\varphi(b-b_\xi)$ has unchanged valuation. If $e=\infty$ the
following congruences are interpreted with $\delta=0$.

Write $\lambda(b)$ for the multiplier of \cite[Theorem~7.3]{BV}.
The definition of the filtration by successive Cartier images gives
\begin{equation}\label{eq:excellent46}
 \mathscr C^h U_b\equiv\lambda(b)\mathscr C^{h-1} U_{s(b)}
                   \pmod{p^{2h}},\qquad
 \overline{\lambda(b)}=H_1(\xi).
\end{equation}
Here are details concerning evaluation. The error in the first
Cartier comparison is $p^2$ times a form whose next $h-1$ images
are divisible by $p^{2(h-1)}$ by \cite[Definition~3.1]{BV}.
At fixed precision, \eqref{eq:propagate46} before specialization,
with $t^p$ as reference target, expresses every image by finite
fractions. The coefficients $s$ admit integral ordinary representatives
and the multiplier does too, by the rank-two comparison, or by
solving for its scalar from the first nonzero vertex coefficient
at each precision. More explicitly, over the generic ring the
coefficient at $-v$ of $\mathscr C^{h-1}U_{s}$ is a unit on the
ordinary unit discs, by the first reduction and \eqref{eq:vertex46}.
The quotient of the corresponding coefficients in
\eqref{eq:excellent46} determines $\lambda$ there modulo $p^{2h}$.
To transfer the identity from the cusp, first clear all powers of
the Laurent denominators at that precision. The resulting identity
of polynomials is faithful by expansion at $t=0$ in the localization
with denominators nonzero modulo $p$ at zero. Equivalently one may
cancel the scalar by cross multiplication before this operation.
The integral ordinary representatives can then be evaluated at $b$.
After evaluation one may expand at $v$ because $b\gamma$ and
$s(b)\gamma$ are units. The first reduction of the comparison
gives the asserted value of the multiplier.

Taylor expansion in the unit parameter has a particularly simple
remainder:
\[
 U_{c+\delta}=U_c+\frac{\delta}{c}E_c+\delta^2 B,\qquad
 B=\sum_{m\ge0}\delta^m\frac{g^{m+2}}{f_c^{m+3}}
        \in\mathcal L_3(c).
\]
The inclusion holds since $v_p(\delta)\ge1$ and
$(m+2)\Delta\subset((m+3)\Delta)^\circ$. Apply $\mathscr C^{h-1}$
and take determinants with $\pi\mathscr C^{h-1}U_c$ after
projection. The constant term cancels and the remainder is divisible
by $p^{h-1+2e}$ by the last assertion after \eqref{eq:iterated46}.
Since $V_j(b)=-b\gamma\,\pi\mathscr C^j U_b$, this gives
\begin{align*}
 D_h(b)&\equiv b\gamma^2\lambda(b)\delta
 \det(\pi\mathscr C^{h-1}U_c,\pi\mathscr C^{h-1}E_c)
                  \pmod{p^{\min(2h,h-1+2e)}}.
\end{align*}
The determinant divided by $p^{h-1}$ is a unit by
\eqref{eq:iterated46}. The reduced leading factor after that
division is $K_h(\xi)$. This proves \eqref{eq:distance46}.
For $e\ge h$ it gives
$\overline{D_h(b)/p^{2h-1}}=K_h(\xi)\overline{\delta/p^h}$.
The equality $\delta\equiv\varphi(b_\xi-b)\bmod p^{h+1}$
from contraction proves \eqref{eq:digit46}.
\hfill$\square$

\begin{corollary}[A converse from two moments]\label{cor:converse46}
For a unit $b$ on this ordinary locus, $s(b)=\varphi b$ if and only
if for every $h\ge1$ the two columns $V_h(b)$ and $V_{h-1}(\varphi b)$
are proportional modulo $p^{2h}$ by a unit. In that case every
$m\ge1$ satisfies
\[
 P_{mp^h-1}(b)\equiv \frac{b}{\varphi b}\lambda(b)
 P_{mp^{h-1}-1}(\varphi b)\pmod{p^{2h}}.
\]
\end{corollary}
\begin{proof}
The forward statement follows by taking the coefficient at $-mv$
in \eqref{eq:excellent46} and multiplying by $-b\gamma$.
Conversely proportionality makes the determinant vanish at the
required precision. Equation \eqref{eq:distance46} then forces
$b=b_\xi$ to every precision. In fact a cofinal set of heights
suffices for this implication.
\end{proof}
\subsection{Finite formulas for the four families}
In the examples in \cite[Definition~43]{Vlasenko} all vertex
coefficients are one. Put $X=b^{-1}$ and set
\[
 L_s(a)=\sum_{\nu_1+\cdots+\nu_s=a}\binom{a}{\nu_1,\ldots,\nu_s}^2
\]
with nonnegative summation variables. Thus $L_0(a)$ is one for
$a=0$ and zero otherwise. Coefficient extraction in
\eqref{eq:vertex46} gives the following univariate formulas.

\smallskip\noindent
\emph{Simplicial family.} Take $g=x_1+\cdots+x_n+(x_1\cdots x_n)^{-1}$
and $v=(-1,\ldots,-1)$. To produce $(m-N)v$ from the remaining
vertices one must use each of the $n$ variables $j=N-m$ times.
There remain $m-nj=N-(n+1)j$ scalar choices, so
\[
 P_N(b)=\sum_{(n+1)j\le N}
 \frac{(-1)^{nj}(N-j)!}{(N-(n+1)j)!\,(j!)^n}X^{N-(n+1)j}.
\]

\smallskip\noindent
\emph{Hyperoctahedral family.}
For $g=\sum_i(x_i+x_i^{-1})$ take $v=e_1$. Exactly $j=N-m$
copies of $x_1^{-1}$ must occur. In the remaining $N-2j$
positions choose $2a$ terms with the other variables. For a constant
term, each positive exponent must occur as often as its negative.
The number of choices is $\binom{2a}a L_{n-1}(a)$, by separating
the $a$ positive and $a$ negative slots. This gives
\[
 P_N(b)=\sum_{2j+2a\le N}(-1)^j
 \binom{N-j}{j}\binom{N-2j}{2a}\binom{2a}{a}L_{n-1}(a)
 X^{N-2j-2a}.
\]

\smallskip\noindent
\emph{Hypercubic family.} For $g=\prod_i(x_i+x_i^{-1})$ take
$v=\mathbf1$. If $r$ nonconstant choices occur, every coordinate
has the same number $j$ of minus signs, since its sum is
$r-2j=m-N$. Thus $m-r=N-2j$ scalar choices remain. No row of
the $r$ selected vertices can be all positive. By inclusion and
exclusion the number of arrays with this property is
\[
 \sum_{a=0}^r(-1)^{r-a}\binom ra\binom aj^n
       =(\Delta_+^r B)(0),\qquad B(y)=\binom yj^n ,
\]
where $\Delta_+B(y)=B(y+1)-B(y)$. For fixed $j$, summing over $r$
therefore multiplies $X^{N-2j}$ by
\[
 \sum_{r\ge0}(-1)^r\binom{N-2j+r}r(\Delta_+^r B)(0)
  =B(-N+2j-1)=(-1)^{nj}\binom{N-j}j^n .
\]
The sum stops at $nj$ by degree. The first equality follows by
expanding the polynomial $B(y)$ in the basis $\binom yr$ and using
$\Delta_+\binom yr=\binom y{r-1}$. Consequently
\[
 P_N(b)=\sum_{2j\le N}(-1)^{nj}\binom{N-j}j^n X^{N-2j}.
\]

\smallskip\noindent
\emph{The $A_n$ family.} Let $A=1+\sum_{i=2}^n x_i$ and
$B=1+\sum_{i=2}^n x_i^{-1}$. Here $g=(x_1+A)(x_1^{-1}+B)$
and $v=e_1$. First expand in $x_1^{-1}$, then in the inverse
variables $x_i^{-1}$ for $i>1$. This gives the same coefficients
as the vertex expansion, since the leading term is $x_1 B$ and
the chosen leading term of $B$ is one. More explicitly,
\[
 U_b=\frac{-X x_1^{-1}}{B}
 \left(1-\frac{X-1-AB}{x_1B}+\frac{A}{x_1^2B}\right)^{-1}.
\]
Choosing the quadratic term $j$ times leaves $N-2j$ linear
terms. Choosing $-AB$ in $a$ of the latter gives
\begin{align*}
 P_N(b)&=\sum_{2j+a\le N}(-1)^{j+a}
 \binom{N-j}j\binom{N-2j}a
 (X-1)^{N-2j-a}\,M_N(j+a),\\
 M_N(q)&=\CT\big(A^q B^{q-N-1}\big)
   =\sum_{i=0}^q(-1)^i\binom qi\binom{N-q+i}i L_{n-1}(i).
\end{align*}
Indeed both nonconstant parts must be used $i$ times in total,
with the same vector of multiplicities. The negative binomial
coefficient is $\binom{q-N-1}i=(-1)^i\binom{N-q+i}i$.
The finite upper bound $i\le q$ follows from the positive power of $A$.

\subsection{Initialization and reproducible fixed points}
Even the two determinant tests can be computed with the same
polynomials. For a unit $b$ write $\theta=b\,d/db$. The reduction
of $\mathscr C U_b$ and the first coordinate of $V_1$ give
\begin{equation}\label{eq:initial46}
 H_1(\xi)=\xi^{p-1}\overline{P_{p-1}(b)},\qquad
 H_2(\xi)=-\bar\gamma\xi^{3p-2}
 \ \overline{\det(V_1(b),\theta V_1(b))/p}.
\end{equation}
For the second equality use $\theta U_b=E_b$. Differentiating
$V_1(b)=-b\gamma\pi\mathscr C U_b$ gives the first column again
plus $-b\gamma\pi\mathscr C E_b$. The repeated column has zero
determinant. Dividing the remaining determinant by $p$ and applying
\eqref{eq:iterated46} at $j=1$ gives \eqref{eq:initial46}.
Differentiation here concerns finite coefficients of the vertex
expansion, so does not differentiate the action of $\varphi$.

The following rows give one nonzero class in each family. The
columns $b_2,b_3$ give the representatives modulo $p^2,p^3$
between zero and the modulus minus one.
\begin{center}
\begin{tabular}{lrrrrrrr}
\toprule
Family&$n$&$p$&$\xi$&$H_1$&$H_2$&$b_2$&$b_3$\\
\midrule
Simplicial &2&5&1&2&1&11&36\\
Hyperoctahedral &4&5&1&2&2&6&31\\
Hypercubic &3&7&2&2&2&37&86\\
$A_n$ &2&7&2&3&1&16&114\\
\bottomrule
\end{tabular}
\end{center}
For the first row, $P_0=1$, $P_1=X$, $P_4=X^4+6X$ and
$P_9=X^9+56X^6+210X^3+20$. At $b=1$ this gives
$D_1=287-7=280$ and $D_1/5\equiv1\bmod5$. Since $K_1=-2$,
the first correction is $5\cdot2$. At $b=11$ the second determinant
gives $D_2/125\equiv3\bmod5$ and $K_2=-2$, giving the next
correction $25\cdot1$. For all four rows the file
\texttt{vertex\_points.py} verifies the finite sums, tests every
choice of the next digit, and lists the excluded residues.
The symmetry groups in these examples can be taken to be cyclic
permutation of the three simplex vertices, signed permutations in
dimension four, independent changes of sign in dimension three,
and permutations of three letters on the roots of $A_2$,
respectively. Their orders and the support indices are prime to
the indicated primes. The tables concern the common ordinary
locus. They make no assertion that both unit conditions are
necessary in every family or that the resulting points have
closed algebraic expressions. The zero class has the known fixed
point zero.

\section{A local obstruction test at any dimension}
\label{sec:obstruct46}

The two vertex coefficients of Section~\ref{sec:general46} can
also be used at a zero of a determinant. In this section all
divisions are first made at the generic prime. We test the resulting
residue for regularity before proceeding to the next digit.
This order is essential when a residue denominator vanishes.

Use one of the four listed families in dimension $n\ge2$, with
the symmetry and lattice hypotheses of Section~\ref{sec:general46}.
Set $x=P_1(t)=t^{-1}+\alpha$, where $\alpha=0$ except for
the $A_n$ family, in which $\alpha=n-3$. Indeed in that family
the index-one formula gives $(t^{-1}-1)-M_1(1)$ with
$M_1(1)=1-L_{n-1}(1)=2-n$. The change from $t$ to $x$ and its
inverse are integral rational changes at every finite unit $t$.
Write
\[
 \sigma(x)=s(t)^{-1}+\alpha,\qquad
 A_j(x)=P_{p^j-1}(t),\quad B_j(x)=P_{2p^j-1}(t),\quad
 L_j=B_j/A_j .
\]
Here $A_0=1$, $B_0=L_0=x$, and the vertex formulas make $A_j$
and $B_j$ monic polynomials. We have $\sigma\equiv x^p\bmod p$.
At a nonzero geometric residue $\xi$ in the $t$-coordinate put
$x_*=\xi^{-1}+\bar\alpha$. Regularity below means regularity
in the local ring of rational functions at $x_*$.

\begin{proposition}[Successive rational obstructions]\label{prop:local46}
Begin with $z_1=x^p$. At step $j\ge1$ form
\begin{equation}\label{eq:localdigits46}
 e_j=\frac{\overline{(L_j(x)-L_{j-1}(z_j))/p^{2j-1}}}
                 {\overline{L'_{j-1}(z_j)/p^{j-1}}}
                 \quad\text{in }\Fp(x).
\end{equation}
Here the prime denotes differentiation before substitution.
If $e_j$ has a pole at $x_*$ then $s$ has no integral rational
continuation there. Otherwise reduce the fraction, lift its
coefficients to integers with denominator a unit at $x_*$,
call the lifted function $\widetilde e_j$, and take
$z_{j+1}=z_j+p^j\widetilde e_j$. Continuation exists exactly
when the procedure never encounters a pole. In that case
\[
        s(t)\equiv(z_{j+1}(x)-\alpha)^{-1}\pmod{p^{j+1}}
\]
locally for every $j$. In particular this gives the digits even
when the determinant in~\eqref{eq:K46} is zero.
\end{proposition}
\begin{proof}
Work first in the generic completion in $x$, whose residue
field is $\Fp(x)$. There both Hasse--Witt factors are units.
The reduction of $\mathscr C^j U_t$ and the first vertex
coefficient give
\[
 \bar A_j=t^{1-p^j}\prod_{\nu=0}^{j-1}H_1(t^{p^\nu}).
\]
The quotient of the two coordinates of~\eqref{eq:excellent46}
is legitimate generically since $\bar A_j\ne0$ and
$\overline{\lambda}=H_1$. It gives
\begin{equation}\label{eq:quotient46}
       L_j(x)\equiv L_{j-1}(\sigma(x))\pmod{p^{2j}}.
\end{equation}
To calculate the derivative, apply~\eqref{eq:iterated46} before
specialization with targets $t,t^p,\ldots,t^{p^i}$.
The proof there uses only that each target reduces to the $p$th
power of the preceding one. Since
$\theta=t\,d/dt=-t^{-1}d/dx$ and
$V_i=-t\pi\mathscr C^i U_t$, differentiation gives
\begin{align*}
 -t^{-1}(A_iB_i'-A_i'B_i)
     &=\det(V_i,\theta V_i)
       =t^2\det(\pi\mathscr C^iU_t,\pi\mathscr C^i E_t),\\
 \overline{(A_iB_i'-A_i'B_i)/p^i}
     &= t^{3-3p^i}\prod_{\nu=0}^{i-1} H_2(t^{p^\nu}) .
\end{align*}
Dividing by $A_i^2$ proves that $L_i'/p^i$ is a generic unit.
Substitution of $z_j$ preserves generic units because its
reduction is $x^p$, transcendental over $\Fp$.

Suppose $z_j\equiv\sigma\bmod p^j$, as holds initially.
Put $\delta=\sigma-z_j$. In a rational Taylor expansion of
$L_{j-1}(z_j+\delta)$ the terms from degree two onward belong
to $p^{2j}$ times the generic ring. Indeed expand its numerator
and denominator by the binomial theorem and invert the latter
by a geometric series about the unit $A_{j-1}(z_j)$.
Thus~\eqref{eq:quotient46} gives
\[
 L_j(x)-L_{j-1}(z_j)
          \equiv\delta L'_{j-1}(z_j)\pmod{p^{2j}} .
\]
This proves both divisions in~\eqref{eq:localdigits46} and
$e_j=\overline{\delta/p^j}$. A local continuation would put
$\delta/p^j$ in the local completion by saturation, so a pole
is impossible. Conversely, a regular residue permits a local
correction maintaining the induction. If all corrections exist,
their sum converges locally to $\sigma$ by completeness and generic
injectivity. Its difference from $\alpha$ reduces at $x_*$
to $\xi^{-p}\ne0$, giving the claimed local inverse.
\end{proof}

\section{Ordinary lifts at primes dividing the symmetry order}

\label{sec:wildordinary}

Problem~46 of \cite{Vlasenko} asks for the fixed points of the
four concrete families listed after Definition~43. The domain
provided by (24), Theorem~44 and Exercise~45 there is the open
set $H_1H_2\ne0$. On that open set the computation in
Section~\ref{sec:general46} works to arbitrary precision under
the hypotheses of that theorem. Determining the largest domain
to which the lift can be continued is a further question.

We now remove the condition on the order of the symmetry group
from the computation for odd primes. The point is to use a
triangular elimination on successive Cartier images of invariant
forms. This avoids averaging.

The resulting tower of congruences also provides the
input for the analysis of varying dimensions in
Section~4\,\cite{P08}.

\subsection{The lift from a pair of columns}
Work in a lattice $\Gamma$, with Cartier extraction defined in
this lattice. Assume that $\Delta$ is reflexive in $\Gamma$, that
its only lattice points are its vertices and zero, and that a
finite group of lattice automorphisms permutes its vertices
transitively. Take
\[
             g=g_0+\sum_{w\in\mathcal V}\mathbf x^w,
             \qquad g_0\in\mathbb Z .
\]
All four families satisfy these hypotheses in their support
lattices. For the hypercube the support lattice consists of
vectors with all coordinates of the same parity, and the index
is a power of two. Thus extraction in this lattice agrees on
the supported series with ambient extraction at every odd prime.
For the other three families the support lattice is the full
lattice. In the $A_n$ case, in homogeneous coordinates of sum
zero, the polytope has inequalities
$\sum_{i\in I}u_i\le1$ for all nonempty proper subsets $I$.
Indeed the sum of the positive coordinates is at most one,
and any such vector of sum zero is a convex combination of
the roots and zero, by distributing the positive mass among
the negative coordinates. This also gives the lattice-point
assertion. The simplex, cross-polytope and cube have the
corresponding assertions directly from their facet inequalities.

Use the vertex definition of $P_N$ in~\eqref{eq:vertex46}.
In this subsection $x=P_1(t)=t^{-1}+\alpha$ for an integer
$\alpha$. To see this, an occurrence of $r>0$ other vertices
in a term of the formula for $P_N$ has sum $(m-N)v$.
Application of the exposing functional gives $m-N<r$.
Consequently the power $m-r$ of $t^{-1}-g_0$ is less than $N$.
The term with $r=0$ has $m=N$ and leading coefficient one.
In particular each $P_N$ is monic of degree $N$ in $x$.

\begin{proposition}[Ordinary lifts without a restriction on the group order]
\label{prop:wild46}
Let $p$ be any odd prime. Define $H_1,H_2$ by the level-one and
normalized level-two coefficient matrices used in
Section~\ref{sec:general46}, with vertex coefficient one.
Write $\mathcal S$ for the $p$-adic completion of
$\Zp[t,1/(\widetilde H_1\widetilde H_2)]$ with any polynomial
lifts of the two reductions. There is a unique
$s\in\mathcal S$, $s\equiv t^p\bmod p$, together with a
multiplier $\lambda\in\mathcal S$, for which
\begin{equation}\label{eq:wildtower}
 \mathscr C^{j+1}U_t-\lambda\,\mathscr C^jU_s
                    \equiv0\pmod{p^{2j+2}}
                  \qquad(j\ge0).
\end{equation}
The identities hold as rational congruences at each precision.
At the cusp this is the lift $q(s)=q(t)^p$ for the canonical
coordinate defined by the vertex logarithmic solution.
The formulas of Proposition~\ref{prop:digits46},
Corollary~\ref{cor:converse46} and
Proposition~\ref{prop:local46} apply for every such prime.
\end{proposition}

\begin{proof}
\emph{Step 1. The integral lattice for elimination.}
First invert $t$, and work over the completion $\mathcal S^\times_t$
of $\Zp[t,t^{-1},1/(\widetilde H_1\widetilde H_2)]$.
The superscript indicates the punctured line.
In the proof, $b$ ranges over $t,t^p,t^{p^2},\dots$.
Put $b_i=b^{p^i}$. All the spaces $\mathcal L_a(b)$ of
Section~\ref{sec:general46} are now taken over this coefficient
ring. Use divisibility of fractions after clearing the Laurent
denominators at each precision. Equivalently, one can use the
vertex expansion, since its leading coefficients are units.
The arguments proving~\eqref{eq:propagate46} and
\eqref{eq:wedge46} use only the support and transitivity:
every invariant polynomial on the vertices has equal
coefficients there, over any coefficient ring. The action of
$\mathscr C$ commutes with every lattice automorphism.
In particular, for $1\le a\le3$,
\[
 \mathscr C\mathcal L_a(b)\subseteq\mathcal L_1(b_1),
 \qquad
 Y\in\mathcal L_a(b),\quad Y\equiv0\bmod p
 \ \Longrightarrow\ Y/p\in\mathcal L_{a+1}(b).
\]
The first inclusion uses $p\ge3$. The determinant formula at
one step is a direct coefficient identity, so it also holds
without restricting the group order. In the notation of
Section~\ref{sec:obstruct46} this gives
\[
 H_1=t^{p-1}\bar A,\qquad
 H_2=t^{3p-3}\overline{(AB'-A'B)/p}.
\]
For the second equality, use $\theta=-t^{-1}d/dx$ and
differentiate the two vertex coefficients as
in~\eqref{eq:initial46}. The unreduced numerator of the
Wronskian has degree $3p-3$ and leading coefficient
$(2p-1)-(p-1)=p$. Hence both reductions are polynomials with
value one at $t=0$. In particular they are nonzero, and their
values at every $b_i$ are units on the punctured open set,
by reduction to powers of $H_1,H_2$.

For $Y\in\mathcal L_1(b)$ the first two terms in its defining
expansion show that modulo $p^2$ it is a combination of $U_b$
and $pE_b$. Indeed $W_1$ consists of constants and
$W_2$ is spanned by $1,g$, while $b$ is a unit.
If $A_*,B_*\in\mathcal L_2(b)$ have invertible determinant of
their residue columns in the basis $U_b,E_b$, then
$\mathscr CA_*,\mathscr CB_*$ span these same two slots at $b_1$
modulo $p^2$. To verify this, write their images as
$u_iU_{b_1}+pv_iE_{b_1}$ modulo $p^2$, $i=1,2$.
By~\eqref{eq:pivot46} and~\eqref{eq:wedge46},
$u_1v_2-u_2v_1$ reduces to $H_2(\bar b)[A_*,B_*]_b$,
a unit. Lifting the $u_i,v_i$ to the coefficient ring and
inverting the two-by-two matrix proves the spanning assertion.

\emph{Step 2. A projection with simultaneous precision at all heights.}
For each $Y\in\mathcal L_3(b)$ we construct a unique pair
$\mathcal P_b(Y)=(c,d)$ of scalars satisfying
\begin{equation}\label{eq:wildprojection}
 \mathscr C^i(Y-cU_b-dE_b)\equiv0\pmod{p^{2i}}
                      \qquad(i\ge0).
\end{equation}
Take $A_i=\mathscr C^iU_b$, $B_0=E_b$, and choose $a_i$ so that
\[
 B_{i+1}=(\mathscr CB_i-a_i A_{i+1})/p,\qquad
 d_0=0,\qquad d_{i+1}=d_i+p^i a_i .
\]
The first reduction of $A_{i+1}$ is a unit multiple of
$U_{b_{i+1}}$, so one can make the numerator divisible by $p$.
Division puts $B_{i+1}$ in $\mathcal L_2(b_{i+1})$.
Equation~\eqref{eq:wedge46} implies inductively that the two
residue columns of $A_i,B_i$ have invertible determinant. Also,
\begin{equation}\label{eq:wildtri}
  \mathscr C^i E_b=d_i A_i+p^i B_i,\qquad
  d_k-d_i\in p^i\mathcal S^\times_t\quad(k\ge i).
\end{equation}

Start with the residual form $Y_0=Y$. At stage $k$ suppose
$\mathscr C^iY_k$ is divisible by $p^{2i}$ for $0\le i\le k$
and $Z_k=p^{-2k}\mathscr C^kY_k\in\mathcal L_3(b_k)$.
The construction is true at $k=0$. By Step 1 choose scalars
$r_k,s_k$ with
\[
       \mathscr C(Z_k-r_kA_k-s_kB_k)\equiv0\pmod{p^2}.
\]
Set
\[
   Y_{k+1}=Y_k-(p^{2k}r_k-p^k d_k s_k)U_b-p^k s_k E_b .
\]
At height $k$ the correction is exactly
$p^{2k}(r_k A_k+s_k B_k)$. At height $i<k$ it is
\[
 (p^{2k}r_k+p^k(d_i-d_k)s_k)A_i+p^{k+i}s_kB_i,
\]
which is divisible by $p^{2i}$. At height $k+1$ the new residual
divided by $p^{2k+2}$ is $\mathscr C(Z_k-r_kA_k-s_kB_k)/p^2$.
The numerator belongs to $\mathcal L_1(b_{k+1})$, so two
divisions place the quotient in $\mathcal L_3(b_{k+1})$.
The scalar corrections are divisible by $p^k$, and summing
them gives~\eqref{eq:wildprojection}.

For uniqueness, a pair in the homogeneous equation satisfies
\[
 (c+d\,d_i)A_i+p^i d B_i\equiv0\pmod{p^{2i}}
\]
for every $i$. The two rows obtained by applying the vertex
projection $\pi$ have unit determinant by~\eqref{eq:pivot46}
and the independence of the residue columns. Thus $p^i\mid d$
for all $i$, and then $p^{2i}\mid c$ for all $i$.
This proves uniqueness, linearity of $\mathcal P_b$, and
$\mathcal P_b(U_b)=(1,0)$, $\mathcal P_b(E_b)=(0,1)$.

We need the gain of two digits at the initial step.
For $Y\in\mathcal L_2(b)$ its residue coordinates agree with
$\mathcal P_b(Y)\bmod p$, because subtracting lifted coordinates
leaves an element of $p\mathcal L_3(b)$. If
$Y\in\mathcal L_1(b)$ and $\mathcal P_b(Y)=0$, this first
implies $Y/p\in\mathcal L_2(b)$. Its projection vanishes by
linearity and torsion-freeness. Repeating the argument gives
$Y/p^2\in\mathcal L_3(b)$ with zero projection. Applying
\eqref{eq:wildprojection} to that quotient gives
\begin{equation}\label{eq:wildgain}
 \mathscr C^iY\equiv0\pmod{p^{2i+2}}\qquad(i\ge0).
\end{equation}

\emph{Step 3. Solving for the parameter.}
Set $u=t^p$, $(a,d)=\mathcal P_u(\mathscr C U_t)$.
Here $a\equiv H_1(t)$ and $d\equiv0\bmod p$.
For a scalar $T$ the geometric expansion gives
\begin{align*}
 U_{u(1+pT)}
 &= U_u+pT E_u+p^2 Z(T),\\
 Z(T)&=\sum_{m\ge0}p^m T^{m+2}
             \frac{(ug)^{m+2}}{f_u^{m+3}}\in\mathcal L_3(u).
\end{align*}
The full left hand side is in $\mathcal L_1(u)$ by the same
expansion starting at degree zero. Write
$(R(T),S(T))=\mathcal P_u(Z(T))$. Both functions preserve
congruences modulo every $p^j$, since $T-T'\in p^j\mathcal S^\times_t$
implies $Z(T)-Z(T')\in p^j\mathcal L_3(u)$ by factoring
$T^{m+2}-(T')^{m+2}$ before summation.
The equations for the two projections are
\[
 a=\lambda(1+p^2R(T)),\qquad
 d=\lambda(pT+p^2 S(T)).
\]
Since $a$ is a unit, the equivalent scalar equation
\[
        T=\frac{d}{pa}(1+p^2 R(T))-pS(T)
\]
has a unique solution. Indeed its right hand side gains a
digit on every difference. The first equation determines
$\lambda$, and the difference
$\mathscr C U_t-\lambda U_{u(1+pT)}$ has vanishing projection.
Equation~\eqref{eq:wildgain} gives~\eqref{eq:wildtower}
for $s=u(1+pT)$. Conversely the tower implies vanishing
projection by~\eqref{eq:wildprojection}, proving uniqueness.

\emph{Step 4. Removing the puncture.}
Equation~\eqref{eq:wildtower} implies~\eqref{eq:quotient46}
at the generic prime by division of the two vertex coefficients.
The calculation of~\eqref{eq:iterated46} applies unchanged,
so the rational recursion~\eqref{eq:localdigits46} computes
$\sigma=s^{-1}+\alpha$ in the generic completion in $x$.
Here we check an additional point at infinity. The initial
approximation $z_1=x^p$ is monic of degree $p$ at infinity.
If $z_j=x^p+O(x^{p-1})$ there with integral Laurent expansion
in $1/x$, then $L_j(x)-L_{j-1}(z_j)$ has degree at most
$p^j-1$ there, since the leading terms cancel. Division by
$p^{2j-1}$ preserves integrality of this expansion. Indeed the
denominators can all be taken monic, so generic divisibility
implies coefficientwise divisibility of the numerator.
Likewise $L'_{j-1}(z_j)/p^{j-1}$ has integral expansion and
leading term $x^{p^j-p}$, by differentiating the leading
term of $L_{j-1}$ and using generic divisibility on the monic
denominator. Thus $e_j$ has degree at most $p-1$ at infinity.
Lifting its reduced numerator and monic denominator without
increasing the numerator degree preserves the assertion for
$z_{j+1}$.

Consequently $(z_{j+1}-\alpha)^{-1}$ has expansion
$t^p(1+O(t))$ integral at zero, and gives $s$ modulo $p^{j+1}$.
To see that $s\in\mathcal S$, represent the same residue on
the punctured open set by a fraction whose denominator is
$t^r(\widetilde H_1\widetilde H_2)^l$. Its Laurent expansion
has no negative powers modulo $p^{j+1}$ by the comparison with
$(z_{j+1}-\alpha)^{-1}$. The comparison is valid after clearing
the denominators, all of whose leading coefficients at zero
are units. As $\widetilde H_1\widetilde H_2$ is a unit at zero,
the numerator is divisible by $t^r$ at this precision.
Cancelling it at every precision gives the assertion by
injectivity into the generic completion. Thus
$s\in t^p(1+t\Zp[[t]])$ in the cusp expansion.

To treat the multiplier, expand~\eqref{eq:wildtower} first
at zero in $t$. This is legitimate modulo every $p^a$ by
clearing denominators in each rational identity and inverting
them in the Laurent series ring in $t$. The factors $f_t,f_s$
are units there, with constant term one. Taking the constant
Laurent monomial in $\mathbf x$ commutes with $\mathscr C$.
Thus, with $F(t)=\CT U_t$, we get
$F(t)\equiv\lambda F(s)\bmod p^{2j+2}$ for every $j$.
The absence of negative powers in $F(t)/F(s)$ removes the
puncture for $\lambda$ by the same argument. The tower now
holds over $\mathcal S$ at every precision by injectivity after
localization at $t$ modulo each $p^a$.

\emph{Step 5. Identification at the cusp.}
For nonnegative integers $Q$ put
\[
          b(Q,t)=t^{-Q}[\mathbf x^{Qv}]U_t .
\]
As in \cite[\S9]{BV} this belongs to $\mathbb Q[Q][[t]]$
in the sense of polynomial dependence coefficient by coefficient.
For completeness, in a term of degree $Q+l$ of $U_t$, let $r$
of the choices be different from the chosen vertex, including
constant choices. The loss in exposing degree is $l\ell(v)$,
and each of the $r$ choices loses at least one. For fixed $l$
there are therefore only finitely many multisets. Their vector
sum must be $(r-l)v$, a condition independent of $Q$.
For a multiset of multiplicities $a_w$ with total $r$, its
multinomial factor is
\[
              \frac{\prod_{i=0}^{r-1}(Q+l-i)}
                   {\prod_{w\ne v}a_w!}.
\]
It vanishes when $r>Q+l$. Including $g_0^{a_0}$ gives the
required polynomial. The exposing degree also excludes negative
$l$ and forces the degree-zero coefficient of $b$ to be one.
In particular $b(0,t)=F(t)$. Put
$G(t)=\partial_Q b(0,t)$ and $q(t)=t\exp(G(t)/F(t))$.
This is the vertex normalization of \cite[Proposition~9.1]{BV}.
Its definition by these polynomials is independent of the prime.

Take the coefficient at $v$ in~\eqref{eq:wildtower} at the
cusp, divide by $t^{p^{j+1}}F(t)$, and use $\lambda=F(t)/F(s)$.
This gives
\[
 \frac{b(p^{j+1},t)}{F(t)}
 \equiv
   \left(\frac{s}{t^p}\right)^{p^j}
   \frac{b(p^j,s)}{F(s)}\pmod{p^{2j+2}} .
\]
At each fixed degree in $t$, both expressions are polynomials
in $p^j$ over $\mathbb Q_p$: expand the power of $s/t^p$ by
the binomial theorem using $s/t^p-1\in t\Zp[[t]]$.
The constant terms in that polynomial variable agree.
Subtract them, divide by $p^j$ and let $j$ tend to infinity.
All higher terms go to zero coefficientwise. The linear terms
give
\[
           pG(t)/F(t)=\log(s/t^p)+G(s)/F(s),
           \qquad q(s)=q(t)^p .
\]
One also obtains $p$-integrality of $q$ directly. Write
$D(t)=q(t)/t=1+\sum_{i\ge1}d_i t^i$. At degree $n\ge1$ in
$D(t)^p=(s/t^p)D(s)$ the right hand side uses only $d_i$
with $i<n$, while the left hand side contains $pd_n$ plus
the coefficient of the truncated $p$th power. If the preceding
$d_i$ are integral, the terms using them on both sides are
congruent modulo $p$ because $s\equiv t^p\bmod p$. Hence
$pd_n\in p\Zp$, proving integrality by induction.

Finally the continuation test and the digit and distance proofs
use only the elementary identities for the successive images,
the tower, and the reduction $s\equiv t^p\bmod p$.
All three inputs have now been established without an assumption
on the order of the group.
\end{proof}

\begin{remark}
The same construction covers a common vertex coefficient
$\gamma\in\mathbb Z$ prime to $p$. Replace $t$ by $T=\gamma t$
and $g$ by $g/\gamma$. The proof works with a rational constant
term integral at $p$. If $s_1,q_1$ refer to the new pencil, set
$s(t)=s_1(\gamma t)/\gamma$ and $q(t)=q_1(\gamma t)/\gamma$.
Then $q(s(t))=\gamma^{p-1}q(t)^p$. This also explains the
normalization of the coefficient in \cite[Theorem~44]{Vlasenko}.
\end{remark}

\section{Periodic cycles with prescribed symmetries}\label{sec:twisted15}

The count in Section~\ref{sec:geometric} records the exact period.
We now distinguish two ways in which a symmetry can preserve a cycle.
It may fix each point, or it may permute the points by a nonzero
translation around the cycle. On the finite-field side, counting
irreducible polynomials invariant under projective transformations
is an established problem, studied for instance by Reis~\cite{Reis15}.
Here the deleted residues depend on the pencil. We impose the deletions
before counting and carry the action back to the periodic lifts.

\subsection{A formula for a finite group}
Let $Q$ be a prime power, $F(x)=x^Q$, and let $U$ be the affine line
over $\overline{\mathbb F}_Q$ with the zeros of a nonzero polynomial
$D\in\mathbb F_Q[X]$ removed. Let $G$ be a finite subgroup of
$\mathrm{PGL}_2(\mathbb F_Q)$ whose elements have no pole on $U$
and preserve it. Write
\[
 g(X)=\frac{a_gX+b_g}{c_gX+d_g},\qquad
 E_{g,r}(X)=(c_gX+d_g)X^{Q^r}-a_gX-b_g\quad(r\ge0).
\]
The notation $Q^0=1$ makes the equation for $r=0$ the fixed point
equation, including the identically zero polynomial for $g=1$.
An $F$-cycle is the orbit of a single point under $F$. Its
stabilizer in $G$ is taken setwise.

\begin{proposition}[Stabilizers and rotation on a cycle]\label{prop:twisted15}
Fix a positive integer $d$. For each subgroup $J\le G$ and
homomorphism $\chi:J\to\mathbb Z/d\mathbb Z$, represent $\chi(g)$
by $r_g$ with $0\le r_g<d$. For every $j\mid d$ put
\[
 L_j=\gcd\bigl(X^{Q^j}-X,\ (E_{g,r_g})_{g\in J}\bigr),\qquad
 B_j=\deg L_j-\deg\gcd(L_j,D).
\]
Then
\[
 M_d(J,\chi)=\frac1d\sum_{j\mid d}\mu(d/j)B_j
\]
counts cycles of length $d$ on which every $g\in J$ acts by
$F^{r_g}$. In particular $M_d(J)=\sum_\chi M_d(J,\chi)$ counts
cycles whose stabilizer contains $J$. The number with stabilizer
exactly $J$ can be computed in decreasing order of subgroup size by
\[
 A_d(J)=M_d(J)-\sum_{J<K\le G}A_d(K).
\]
The number of $G$-orbits of length-$d$ cycles with stabilizer
conjugate to $J$ is
\[
 \frac{|J|}{|G|}\sum_{K\ \mathrm{conjugate\ to}\ J}A_d(K),
\]
where each subgroup in the sum is counted once.
\end{proposition}

\begin{proof}
The coefficients of $g$ belong to $\mathbb F_Q$, so that
$gF=Fg$ on $U$. Suppose $g$ maps a cycle of length $d$ onto itself.
If $g(x)=F^r(x)$ at one point, then
$g(F^i(x))=F^{i+r}(x)$ at every point. The shift is unique modulo
$d$, since $F^i(x)=x$ holds exactly for multiples of $d$. Composition
adds these shifts, giving the asserted homomorphism on the stabilizer.

For fixed $\chi$, the shift tests are the equations $E_{g,r_g}(x)=0$
on $U$. Scaling a representative matrix multiplies the corresponding
polynomial by a nonzero scalar and has no effect on the monic gcd.
The derivative of $X^{Q^j}-X$ is $-1$, so $L_j$ is square-free.
Discarding its common roots with $D$ removes exactly $\deg\gcd(L_j,D)$
points, even when $D$ has multiple zeros. Consequently $B_j$ is the
number of points satisfying all the tests and having period dividing $j$.

Keep the original shifts $r_g$ for every divisor $j$. A point of
period $e\mid d$ satisfying the tests then contributes
\[
 \sum_{e\mid j\mid d}\mu(d/j)
   =\sum_{v\mid d/e}\mu(v)
   =\begin{cases}1&e=d,\\0&e<d.\end{cases}
\]
Thus the sum retains exactly the points of period $d$. The tests
hold on whole cycles, which explains division by $d$. On each
surviving cycle there is exactly one shift map on $J$. This proves
the formula for $M_d(J)$. Partitioning the cycles it counts by their
actual stabilizers gives the recursion. Stabilizers along an orbit
are conjugate, and the orbit of a cycle with stabilizer $J$ has
$|G|/|J|$ elements. The last formula follows by counting these
elements before dividing by the orbit size.
\end{proof}

\subsection{The hypercubic unit discs}
Take $n\ge2$, $Q=p$ and $c=\bar a^2$. Set
\[
 D(X)=
 \begin{cases}
 XH_1(X)&n=2,3,\\
 XH_1(X)H_2(X)&n\ge4.
 \end{cases}
\]
We exclude the zero disc throughout because inversion is undefined
there. It contributes one additional fixed point to the untwisted
count on all discs. On $U$ the maps
\[
 \nu(x)=-x,\qquad \iota(x)=c/x,\qquad \tau(x)=-c/x
\]
together with the identity form a group $G$ of order four.
Indeed $\nu$ and $\iota$ commute, square to the identity and have
product $\tau$. They are distinct because $p$ is odd and $c\ne0$.
Theorem~\ref{th:periods} shows that $U$ is invariant and that the
bijection $x\mapsto b_x$ intertwines $F$ with $s$ and these two
generators with negation and $t\mapsto a^2/t$, respectively.

\begin{corollary}[Pointwise and half-period actions]\label{cor:klein15}
Write $M_d(g)=M_d(\langle g\rangle)$ for $g=\nu,\iota,\tau$.
For each such $g$, use the following test polynomial in
Proposition~\ref{prop:twisted15}, summing the counts for $r=0$
and, only if $d$ is even, $r=d/2$:
\[
\begin{array}{c|c}
 g & E_{g,r}(X)\\ \hline
 \nu & X^{p^r}+X\\
 \iota & X^{p^r+1}-c\\
 \tau & X^{p^r+1}+c
\end{array}
\]
The number $B$ of unit cycles of exact length $d$ stabilized by
all of $G$ is one if $d=2$, $p\equiv3\pmod4$ and
$\gcd(X^2+c,D)=1$, and zero otherwise. If $C=M_d(\{1\})$ is the
total number of unit cycles of this length, the numbers of
$G$-orbits of cycles of sizes one, two and four are respectively
\[
 B,\qquad
 \frac{M_d(\nu)+M_d(\iota)+M_d(\tau)-3B}{2},\qquad
 \frac{C-M_d(\nu)-M_d(\iota)-M_d(\tau)+2B}{4}.
\]
\end{corollary}

\begin{proof}
Each involution has shift $r$ satisfying $2r=0$ modulo $d$.
This gives precisely the indicated shifts, and clearing the unit
denominator gives the three polynomials. For a cycle stabilized by
all of $G$, the shift homomorphism has image of order at most two,
since a cyclic group has at most two elements killed by two.
Negation has no fixed point on $U$, so this image has order two.
Its kernel is generated by $\iota$ or $\tau$. In the former case
every point satisfies $x^2=c$, hence equals $\pm\bar a$ and has
degree one. Negation exchanges these two points, contradicting
stability of either singleton. In the latter case $x^2=-c$.
The two roots form a single degree-two cycle exactly when $-1$
is a nonsquare in $\Fp$, equivalently $p\equiv3\pmod4$. In that
case the irreducible quadratic contributes its cycle precisely
when coprime to $D$. Negation then exchanges its roots and
$\tau$ fixes both, proving the converse.

The subgroup generated by $g$ is maximal proper, so exactly
$M_d(g)-B$ cycles have that stabilizer. Subtracting these three
counts and $B$ from $C$ leaves $C-\sum_g M_d(g)+2B$ cycles with
trivial stabilizer. Dividing by the respective orbit sizes gives
the formulas.
\end{proof}

\begin{example}[Two different deletions at three]\label{ex:klein15}
Let $p=3$ and $d=2$. Here $c=1$. The six elements of
$\mathbb F_9\setminus\mathbb F_3$ form three cycles. Two elements
satisfy $x^2=-1$, and the other four satisfy $x^4=-1$ because
$x^8=1$ and $x^4=1$ would imply $x^2=\pm1$. On the latter four
elements $F(x)=x^3=-1/x=\tau(x)$. Neither $\iota$ nor $\nu$ acts
there as the identity or as $F$, by the displayed equations.
For $n=2$ the formula for $H_1$ gives $1+2^2X^2=1+X^2$ over
$\mathbb F_3$, so only the last two cycles survive. They comprise
one orbit of size two. For $n=3$ we have $H_1=1+2^3X^2=1-X^2$.
All three cycles survive, and the additional cycle has stabilizer
$G$. Its two periodic lifts are exactly $\pm ia$, $i^2=-1$, by
the inversion identity on the lifted cycle.
\end{example}

\appendix
\section{Reproducible arithmetic checks}\label{app:checks}

\subsection{Cusp coefficients and digit operators}

The programs and reference outputs are in the \texttt{reproducibility} directory. Use Python 3.9 or later with assertions enabled. The script \texttt{check\_digits.py} uses $p=3,5,7$, $n=2,3,4,8$, and $r=0,1,2$. It writes $s=t^p\sigma(X)$ with $X=t^2$ here, and computes $\sigma$ by iterating the cusp identity
\[
 \log\sigma(X)=p\,\mathcal H(X)-\mathcal H(X^p\sigma(X)^2),
 \qquad \mathcal H(t^2)=G(t)/F(t).
\]
A change in $\sigma$ divisible by $X^j$ changes the argument of the second term by a multiple of $X^{p+j}$. Thus the iteration stabilizes at every prescribed degree. Multiplying \eqref{eq:cong} by $t^{pM}$, the script checks all $13$ coefficients through $X^{12}$ for each $p,n,r$ and $m=1,3$, giving $936$ comparisons.

The test functions $1,x,x^3-2x+1$ and arguments $u=1,2,-1$ give $1\,296$ checks of each of \eqref{eq:reflect} and \eqref{eq:carry} at $x=-2,0,1,4$, and $648$ checks of \eqref{eq:digit} on the two rays. For \eqref{eq:det} the script retains $u$ as an indeterminate in $108$ determinants. For the pair $1,x$, the coefficient at degree $p^r$ after division by $p^r$ is $(-4)^n$ modulo $p$ in each of the $36$ cases, witnessing the exact valuation. The reference output is \texttt{check\_digits.txt}.

\subsection{The Cartier matrix and the inversion identity}

The script \texttt{arithmetic.py} carries out the tests in this and the next subsection. The expected output appears in \texttt{arithmetic.txt}.

For the independent matrix calculation in Section~\ref{sec:cartier}, the elementary coefficient used by the program is
\[
 [\mathbf x^{j\mathbf1}]\,g^i f_t^m
 =\sum_{\substack{0\le k\le m\\k+i\ge j\\k+i\equiv j\bmod 2}}
     \binom mk(-t)^k\binom{k+i}{(k+i-j)/2}^{n}.
\]
Indeed each coordinate of $g^{k+i}$ has the same required exponent $j$. The program forms the determinant modulo $p^2$, checks divisibility by $p$, and only then divides by $p$ and reduces. It makes $4\,542$ comparisons against \eqref{eq:polynomials}--\eqref{eq:hw-polys} for odd primes through $43$ and $2\le n\le4p+3$, using the distinct arguments in $\{1,2,p-1,2^{-n}\bmod p^2\}$. It also makes $1\,068$ nonvanishing checks on $N$ for $5\le p\le43$ and $n\not\equiv3\bmod p$ in that range. Here \eqref{eq:num} is tested as a polynomial formula, including in low dimensions.

For $170$ pairs of ordinary arguments the program lifts both entries $t,I(t)$ independently. At step $j$ eliminate $U$ between the $m=1,3$ congruences in \eqref{eq:cong} using
\[
 \mathcal D_j(y)=P_{p^j}(t)P_{3p^{j-1}}(y)
                  -P_{3p^j}(t)P_{p^{j-1}}(y).
\]
Starting from $y\equiv t^p\bmod p$, compute $f=\mathcal D_j(y)$ and $g=\mathcal D_j(y+p^j)-f$ modulo $p^{2j}$. The program checks $p^{2j-1}\mid f,g$ and $p^{2j}\nmid g$. Since the terms quadratic in $p^j\delta$ vanish modulo $p^{2j}$, the update $y\mapsto y+p^j\delta$ uses
\[
 \delta\equiv-\frac{f/p^{2j-1}}{g/p^{2j-1}}\pmod p .
\]
It checks the new determinant and compares the product of the two independent lifts with $4^{-n}$ modulo $p^{j+1}$ at the final height.

\subsection{Recovering principal parts from the original moments}

In five singular discs where $A$ is a unit, the same two rays provide a check of the predicted poles. For $r=2,3$ form
\[
 Q_r(z,Y)=E_{p^r}(z,1)E_{3p^{r-1}}(Y,1)
              -E_{3p^r}(z,1)E_{p^{r-1}}(Y,1).
\]
Equation \eqref{eq:cong}, after the index reversal, gives
\[
 E_{mp^r}(z,1)\equiv c E_{mp^{r-1}}(\tau,1)\pmod{p^{2r}}
 \qquad(m=1,3).
\]
Thus $Q_r(z,\tau)\equiv0\bmod p^{2r}$. Also, with $\theta_Y=Y\,d/dY$,
\[
 (\theta_Y Q_r)(z,\tau)\equiv c\,\Delta_{r-1}(\tau;1,x)\pmod{p^{2r}}.
\]
The proof of \eqref{eq:det} applies to $\tau$ because $\bar\tau=z^p$ is transcendental and each further $p$th power remains so. This derivative consequently has generic valuation $r-1$.

Choose the approximation $\alpha_0=pB_*/A_*$, using the linear coefficient with the precision appropriate to \eqref{eq:num} or \eqref{eq:cubic}, and $B^\dagger$ in characteristic three. In these five examples $\alpha\equiv\alpha_0\bmod p^r$. Set $Y_0=z^p\exp(\alpha_0)$ and write $\alpha=\alpha_0+p^r\delta$. Taylor expansion in the logarithmic coordinate gives
\[
 Q_r(z,\tau)\equiv Q_r(z,Y_0)+p^r\delta\,(\theta_YQ_r)(z,Y_0)
                      \pmod {p^{2r}},
\]
since $rj-v_p(j!)\ge2r$ for $j\ge2$ and $r\ge2$. The derivative at $Y_0$ agrees with the derivative at $\tau$ modulo $p^r$. Hence $Q_r(z,Y_0)$ is divisible by $p^{2r-1}$ and
\[
 \bar\delta=-\frac{Q_r(z,Y_0)/p^{2r-1}}
                   {(\theta_Y Q_r)(z,Y_0)/p^{r-1}}\pmod p .
\]
In each case write $B^\circ$ for the polynomial used in $\alpha_0=pB^\circ/A_*$. The linear coefficient previously computed in the relevant discrepancy is
\[
 k_1=\overline{\frac{B^\circ-A_*(\alpha/p)}{p^{r-1}}}
 =\overline{\frac{A_*(\alpha_0-\alpha)}{p^r}}=-A\bar\delta .
\] The program evaluates the quotient by cross multiplication in the truncated series ring at $z_*$. Specifically, it verifies both divisibilities before reduction, finds the first nonzero coefficient of each reduced series strictly below the cutoff, and subtracts the order of the numerator from that of the denominator. The difference is the pole order because $A(z_*)\ne0$. The comparison with \eqref{eq:quadratic}, \eqref{eq:ternary} or \eqref{eq:cubic} then uses the full available truncation, without inverting a vanishing denominator.

\begin{center}
\begin{tabular}{cccccc}\toprule
$n$&$p$&$z_*$&$r$&Last degree checked&Pole order\\\midrule
8&3&1&2&17&3\\
14&3&1&2&17&3\\
6&11&1&2&41&9\\
13&5&$-1$&3&88&9\\
23&5&1&3&88&9\\\bottomrule
\end{tabular}
\end{center}

\subsection{Symbolic checks and the two fixed points}

The program \texttt{incompat.py} works in $\Fp[z]$ for the factorizations in Section~\ref{sec:cubica} and in $\mathbb Q$ for the Taylor coefficients producing $105/128$. The program \texttt{sweep.cu} computes $H_1(a),H_2(a)$ for $2\le n\le1000$ and all $45$ odd primes below $200$. The CPU version produced \texttt{sweep\_cpu.tsv}. The program \texttt{compare.py} independently computes each row from the matrix of Section~\ref{sec:cartier}. The counts refer to pairs $(n,p)$.
\begin{center}
\begin{tabular}{lrrr}\toprule
 & $H_2(a)=0$ & $H_2(a)\ne0$ & Total\\\midrule
$H_1(a)=0$ & $2\,888$ & $10\,113$ & $13\,001$\\
$H_1(a)\ne0$ & $1\,000$ & $30\,954$ & $31\,954$\\\midrule
Total & $3\,888$ & $41\,067$ & $44\,955$\\\bottomrule
\end{tabular}
\end{center}
In dimensions two and three the second determinant can vanish on an admitted disc. In dimensions at least four only the entry with both determinants nonzero admits specialization in the stated sense. The checks concern finitely many pairs. The all-prime assertion follows from the preceding proofs.

\subsection{Vertex coefficients and cycles}
The program \texttt{vertex\_points.py} checks the four vertex
formulas in Section~\ref{sec:general46}. The script
\texttt{verify\_extensions.py} also tests the roots over extensions
of $\mathbb F_3$ and the cycle counts.

\section*{Code and reproducibility}

The version-specific computational supplement, including all twelve
English manuscripts (PDF and LaTeX source), executable scripts, input
data and recorded outputs, is archived on Zenodo at
\doi{10.5281/zenodo.25705791}. The complete source-to-file correspondence for this
article is listed under \texttt{P02} in
\texttt{ScriptMap.csv}. Extract the earlier computational programs from
\path{Archive/Five_Papers_R14_Programs_EN.zip} and enter
\path{II_Excellent_Frobenius_EN}.
Selected files in that directory are
\path{reproducibility/arithmetic.py},
\path{reproducibility/check_digits.py},
\path{new_checks/vertex_points.py}.
Additional entry points are \path{Verification/II_checks.py}.
Run with assertions enabled, following the corresponding README files.
The recorded computations have the ranges and roles specified in the
text. They do not certify every proof or settle unrestricted conjectures.

The computational supplement is stored under
\texttt{II\_Excellent\_Frobenius\_EN} in
\texttt{Five\_Papers\_R14\_Programs\_EN.zip}.
The archived scripts and their logs distinguish exact finite calculations
used in the proofs from numerical examples.

The file \path{Verification/II_checks.py} includes a check of the orbit
example in characteristic three.

\section*{Provenance}
This manuscript is part of a series on periods, congruences and
arithmetic obstructions. OpenAI ChatGPT and Codex assisted with
mathematical drafting, literature comparisons, computational
checks and the reorganization of the proofs. The accompanying
review records which checks were performed. No formal verification
or independent review of every proof is claimed.

\end{document}